\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ball}{\overline{B}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\begin{document}

\title[Uniform sample approximation of penalized suprema]{Uniform sample approximation of penalized suprema}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{abstract}
An i.i.d.\ sample from a Borel probability law on a separable metric space supplies both anchors and reusable candidates for maximizing $f(y)-\lambda d(x,y)^2$. Let $D_n$ be the empirical mean shortfall maximized over one batch-dependent $L$-Lipschitz score. On one probability-one event, $D_n$ converges to a deterministic limit for all $L,\lambda>0$. At each fixed scale we obtain finite-$L^q$ convergence and exponential deviation bounds without moment assumptions. The limit vanishes exactly when every closed ball of radius below $L/\lambda$ about a support point lies in the support and is totally bounded. On connected countable unit graphs with $L>\lambda$, this criterion is equivalent to full support and local finiteness. For $\lambda<L\le 3\lambda$ we obtain an exact missing-neighbor formula. For standard Gaussian sampling in $\mathbb{R}^d$, $\mathbb{E}[D_n]$ has order $(\log n/n)^{1/d}$ for $d\ge 2$ and $n^{-1}\exp((L/(2\lambda))\sqrt{2\log n})$ for $d=1$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In quadratic Kantorovich duality, distributionally robust optimization, and metric Hamilton--Jacobi theory, an objective $f : X \to \R$ on a metric space $(X, d)$ is replaced by its quadratically penalized envelope
\[
  P_f(x, y) = f(y) - \lambda d(x, y)^2,
  \qquad
  Q f(x) = \sup_{y \in X} P_f(x, y),
\]
a maximization variant of the metric Hopf--Lax operator \cite[\S 3]{AmbrosioGigliSavare2014}. When the underlying space is accessed only through an independent random sample $X_1, \dots, X_n$ drawn from a probability measure $\mu$ on $X$, a recurring discretization uses the observed batch simultaneously in two roles: as the list of anchor points at which $Q f$ is averaged, and as the pool of reusable candidate points $A_n = \{X_1, \dots, X_n\}$ over which the inner maximization is restricted. Multi-start particle ascent (MPA) reassigns particles to batch maximizers of their respective penalized objectives before local optimization \cite[\S 4 and Appendix~D.2]{Abdollahpoorrostam2026}. A related discretization for compact Wasserstein ambiguity sets controls their Hausdorff distance via the covering radius \cite[Theorem~3.4]{LiuYuanZhang2021}. Our quantity measures the average loss in the penalized objectives themselves. In sequential learning or adversarial training, the score $f$ evaluated on the batch typically depends on $(X_1, \dots, X_n)$ itself. This motivates taking the supremum over a \emph{single} Lipschitz score chosen after observing the sample.

\subsection{Formulation and main results}\label{subsec:setup}

Throughout the general metric analysis, let $(X, d)$ be a nonempty separable metric space and let $\mu$ be a Borel probability measure on $(X, d)$. Write $B(x, r) = \{y \in X : d(x, y) < r\}$ and $\ball(x, r) = \{y \in X : d(x, y) \le r\}$ for open and closed balls of radius $r \ge 0$, and let
\[
  S = \supp\mu = \bigl\{x \in X : \mu\bigl(B(x, r)\bigr) > 0 \text{ for every } r > 0\bigr\}
\]
denote the closed topological support of $\mu$. Because $(X, d)$ is separable, $X \setminus S$ is a countable union of $\mu$-null open balls, so $\mu(S) = 1$ and $S \ne \varnothing$. Let $X_1, X_2, \dots$ be independent $X$-valued random variables with law $\mu$ on a probability space $(\Omega, \mathcal{F}, \Prob)$, and for each integer $n \ge 1$ define the random candidate set and empirical measure
\[
  A_n = \{X_1, \dots, X_n\},
  \qquad
  \mu_n = \frac{1}{n}\sum_{i=1}^n \delta_{X_i}.
\]
Throughout, $\subseteq$ allows equality. Repeated draws enter $\mu_n$ with their anchor multiplicities while leaving the candidate set $A_n$ unchanged, and distinct anchors may select the same candidate $a \in A_n$.

For parameters $L > 0$ and $\lambda > 0$, denote by $\Lip_L(X)$ the set of all real-valued functions $f : X \to \R$ satisfying $\abs{f(y) - f(z)} \le L d(y, z)$ for all $y, z \in X$. Set
\begin{equation}\label{eq:scales}
  h(r) = L r - \lambda r^2,
  \qquad
  R = \frac{L}{\lambda},
  \qquad
  H = \frac{R}{2} = \frac{L}{2\lambda},
  \qquad
  M = h(H) = \frac{L^2}{4\lambda}.
\end{equation}
For every $f \in \Lip_L(X)$ and $x, y \in X$, we have $P_f(x, y) - f(x) \le h(d(x, y)) \le M$, and $P_f(x, y) \le f(x) = P_f(x, x)$ whenever $d(x, y) \ge R$. Consequently $f(x) \le Q f(x) \le f(x) + M$ is finite everywhere, only competitors at distance strictly less than $R$ can strictly improve upon the anchor itself, and no completeness of $(X, d)$, attainment of $Q f(x)$, or moment assumption on $\mu$ is required.

Our object of study is the shared-score empirical sample-restriction loss
\begin{equation}\label{eq:def-Dn}
  D_n(L, \lambda)
  = \sup_{f \in \Lip_L(X)} \frac{1}{n}\sum_{i=1}^n
    \Bigl(Q f(X_i) - \max_{a \in A_n} P_f(X_i, a)\Bigr).
\end{equation}
When $(L, \lambda)$ are fixed from context we abbreviate $D_n = D_n(L, \lambda)$. Because each anchor $X_i$ belongs to $A_n$, every summand in~\eqref{eq:def-Dn} lies in $[0, M]$, and hence $0 \le D_n(L, \lambda) \le M$ deterministically. A single score $f \in \Lip_L(X)$ is shared across all $n$ anchors. Taking separate suprema over $f$ at different anchors can strictly overestimate~\eqref{eq:def-Dn} (Remark~\ref{rem:graph-sharpness}).

Our main results characterize the asymptotic behavior of $D_n(L, \lambda)$ across general separable metric spaces, discrete unit graphs, compact regular spaces, and Euclidean Gaussian laws:

\begin{enumerate}
  \item \emph{Simultaneous deterministic limit and fixed-scale integrability} (Section~\ref{sec:limit}, Theorem~\ref{thm:limit}). Extending the anchorwise gap to unsampled points via the fallback envelope $Q_A^+ f(x) = \max\{f(x),\allowbreak \max_{a \in A} P_f(x, a)\}$ defines an infimum $D_*(L, \lambda) \in [0, M]$ over nonempty finite subsets $A \subseteq S$. On one probability-one event independent of $(L, \lambda)$, one has $D_n(L, \lambda) \to D_*(L, \lambda)$ simultaneously for all $L, \lambda > 0$. For each fixed pair $(L, \lambda)$, convergence also holds in $L^q$ for every $1 \le q < \infty$ without moment assumptions on $\mu$, and $\Prob\{\abs{D_n - D_*} > \varepsilon\} \le C_\varepsilon e^{-c_\varepsilon n}$ for every $\varepsilon > 0$. Remark~\ref{rem:ui-and-scale} exhibits a heavy-tailed example where the raw payoffs have infinite mean and two-vertex moving-scale sequences $(L_n, \lambda_n)$ with $L_n/\lambda_n = 2$ where $D_n(L_n, \lambda_n) \to 0$ almost surely while $\E[D_n(L_n, \lambda_n)] = 1$.

  \item \emph{Exact fixed-scale radius and support criterion} (Section~\ref{sec:criterion}, Theorem~\ref{thm:criterion}). For fixed $L, \lambda > 0$, one has $D_*(L, \lambda) = 0$ if and only if for every $x \in S$ and every radius $0 < s < R = L/\lambda$, the closed ball $\ball(x, s)$ in $X$ is contained in $S$ and totally bounded. The cutoff $s < R$ is sharp for both requirements (Remark~\ref{rem:boundary-and-uniformity}). On a geodesic metric space, consistency for even one parameter pair forces full support $S = X$ and total boundedness of all bounded sets (Corollary~\ref{cor:geodesic}).

  \item \emph{Unit-graph shell bounds, threshold dichotomy, and arbitrarily slow rates} (Sections~\ref{sec:graph}--\ref{sec:slow}, Theorems~\ref{thm:graph} and~\ref{thm:slow}). On any connected countable undirected graph with unit edge lengths, let $\Delta_j = L - (2j - 1)\lambda$ and $K = \#\{j \ge 1 : \Delta_j > 0\}$. Theorem~\ref{thm:graph} traps $D_n$ deterministically between $\Delta_{r(x)}$-weighted and $(h(K) - h(r(x) - 1))$-weighted empirical masses of anchors within distance $K$ of $X \setminus A_n$, using a single negative-distance score for the lower bound. In particular, $D_n = 0$ for $L \le \lambda$; $D_n = (L - \lambda)\mu_n\{x : \text{some neighbor of } x \text{ is absent from } A_n\}$ for $\lambda < L \le 3\lambda$; and for $L > \lambda$, $D_n \to 0$ almost surely if and only if the graph is locally finite and $S = X$. For $L>\lambda$, Proposition~\ref{prop:occupancy} computes the mean frequency of incomplete balls on locally finite graphs and bounds the expected loss even on graphs of infinite degree. It yields $\E[D_n]\asymp 1/n$ on a geometric ray. On every infinite connected locally finite unit graph, Theorem~\ref{thm:slow} gives, for each positive sequence $a_n\to0$, a single full-support law with all exponential distance moments for which $D_n/a_n\to\infty$ almost surely and $\E[D_n]/a_n\to\infty$ for all $L>\lambda$.

  \item \emph{Compact covering transfer and Euclidean Gaussian rates} (Sections~\ref{sec:gauss-multi}--\ref{sec:gauss-line}, Proposition~\ref{prop:compact}, Theorem~\ref{thm:gauss}, and Lemma~\ref{lem:spacing}). On totally bounded spaces with full support, $D_n$ is sandwiched up to constants and exponentially rare events by the global covering radius $\rho_n = \sup_{y \in X} d(y, A_n)$, yielding $\E[D_n] \asymp (\log n / n)^{1/s}$ under $s$-regular ball masses. For $\mu = \mathcal{N}(0, I_d)$ on $\R^d$, Theorem~\ref{thm:gauss} establishes
  \[
    \E\bigl[D_n(L, \lambda)\bigr] \asymp
    \begin{cases}
      n^{-1}\exp\bigl(H\sqrt{2\log n}\bigr), & d = 1, \\
      (\log n / n)^{1/d}, & d \ge 2.
    \end{cases}
  \]
  While $d \ge 2$ admits an anchor-conditioned spatial net whose Gaussian density penalty is integrable, that integral diverges for $d = 1$. On the line we combine a one-sided inward spacing estimate (Lemma~\ref{lem:spacing}) retaining the boundary factor $H - \abs{y - x}$ across shells of width $1/b$ ($n\phi(b) = b$) with a single $L$-Lipschitz score whose penalized payoffs for different anchors peak at $\asymp b$ separated points near $b - 2$. Remark~\ref{rem:moving-mass} contrasts this rate with classical maximal Gaussian spacings \cite{Deheuvels1985} and with the moving-minimum ball mass in \cite[Remark~D.2]{Abdollahpoorrostam2026}, crediting the prior formal correction in~\cite{GoogleDeepMind2026MPA}.

  \item \emph{Presentation move graphs and atomic Wasserstein budgets} (Section~\ref{sec:ac}, Propositions~\ref{prop:ac-graphs} and~\ref{prop:dirac-budget}). On marked $k$-tuple presentation graphs ($k \ge 2$) of the free group $F_k$, charging unit cost for conjugation by an arbitrary word versus by a single generator letter preserves connected components (with or without canonical isolated last-generator stabilization) while flipping the basis component between infinite degree and local finiteness, and hence changing uniform consistency for full-support laws and $L > \lambda$. Separately, for a nonempty terminal set at attained distance $a > 0$ from $x$, maximizing terminal probability in the closed $p$-Wasserstein $\varepsilon$-ball about $\delta_x$ yields $\min(1, (\varepsilon/a)^p)$ with zero right derivative at $\varepsilon = 0$ for all $p > 1$, giving no first-order test for ordinary or stabilized Andrews--Curtis solvability.
\end{enumerate}

\subsection{Relation to realized particle outputs and scope limits}\label{subsec:output-transfer}

The loss~\eqref{eq:def-Dn} transfers directly as an upper bound whenever a multi-start procedure dominates the raw batch on the realized draw.

\begin{proposition}\label{prop:output-transfer}
Let $(X_1, \dots, X_n) \in X^n$, let $\widehat{Y}_1, \dots, \widehat{Y}_n \in X$ be arbitrary points associated with the anchors $X_1, \dots, X_n$, and let $\widehat{f} \in \Lip_L(X)$. If the realized outputs satisfy
\begin{equation}\label{eq:domination}
  P_{\widehat{f}}(X_i, \widehat{Y}_i) \ge \max_{a \in A_n} P_{\widehat{f}}(X_i, a)
  \qquad \text{for every } i \in \{1, \dots, n\},
\end{equation}
then
\[
  0 \le \frac{1}{n}\sum_{i=1}^n \bigl(Q\widehat{f}(X_i) - P_{\widehat{f}}(X_i, \widehat{Y}_i)\bigr)
  \le D_n(L, \lambda).
\]
\end{proposition}

\begin{proof}
Because $\widehat{Y}_i \in X$, each summand $Q\widehat{f}(X_i) - P_{\widehat{f}}(X_i, \widehat{Y}_i)$ is nonnegative. Substituting~\eqref{eq:domination} at each $i \in \{1, \dots, n\}$ and taking the supremum over $\widehat{f} \in \Lip_L(X)$ yields~\eqref{eq:def-Dn}.
\end{proof}

Algorithm~1 of \cite{Abdollahpoorrostam2026} distinguishes plain particle ascent (PA), with reassignment disabled, from MPA. The comparison here concerns the latter convention in Appendix~D.2, with reassignment before ascent and at output. Plain PA need not satisfy~\eqref{eq:domination}. For example, let $X=\R$, $A_2=\{0,1\}$, $\lambda=1$ and $f(t)=1-\cos(\pi t)$, with $L=\pi$. Starting at anchor $0$, every gradient step stays there with payoff zero, yet candidate $1$ gives payoff one.
\begin{enumerate}
  \item \emph{Data-dependent scores.} Appendix~D.2 of~\cite{Abdollahpoorrostam2026} treats a fixed Lipschitz differentiable loss with $L_{zz}$-Lipschitz gradient and uses $0<\eta<2/(L_{zz}+2\lambda)$ for the step size. In the finite-dimensional Euclidean setting of~\cite{GoogleDeepMind2026MPA}, finite-step MPA satisfies~\eqref{eq:domination} pointwise even at the upper endpoint. For the exact-limit output the formal comparison is almost sure for the fixed loss, with strict step bound and a sampling law of finite second moment and everywhere positive density. Such score-specific events need not have a common intersection of probability one. A fitted score must satisfy~\eqref{eq:domination} with its actual outputs.
  \item \emph{No reverse algorithmic lower bound.} For a singleton batch at $x$ in $\R$, the score $f=0$ has an exact optimizer at $x$. Yet $D_1=M>0$ by testing $w\mapsto L\abs{w-x}$. The lower bounds for~\eqref{eq:def-Dn} and finite tests give no lower bound on MPA optimization error.
  \item \emph{No conjecture decision.} Section~\ref{sec:ac} studies sampling on a presentation component already specified as the probability space and provides neither a membership test nor a path-length bound for the open Andrews--Curtis conjectures.
\end{enumerate}

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany completed editorial review. The following contributions to the mathematics, literature search, text and computational checks were made with AI tools.

\begin{itemize}
  \item Two initial research notes generated with \textnormal{OpenAI GPT-6.3 Astra} (January~1, 2027) derived the full-support all-scale total-boundedness equivalence, the unit-graph threshold at $L = \lambda$, and the degree comparison between arbitrary-word and single-letter conjugations on marked presentation graphs, as well as the atomic $p$-Wasserstein event-splitting formula of Proposition~\ref{prop:dirac-budget} and source inspections of~\cite{Abdollahpoorrostam2026,GoogleDeepMind2026Hedging,GoogleDeepMind2026MPA,Schneider2026}.
  \item \textnormal{OpenAI Codex (GPT-6.3 Astra)} (January~1, 2027) developed the simultaneous all-scale deterministic limit and fixed-scale radius-$L/\lambda$ characterization (Theorems~\ref{thm:limit} and~\ref{thm:criterion}), the multi-shell unit-graph bounds and first-shell identity (Theorem~\ref{thm:graph}), the occupancy comparisons and exponential-moment slow-convergence construction (Proposition~\ref{prop:occupancy} and Theorem~\ref{thm:slow}), the compact covering transfer (Proposition~\ref{prop:compact}), the multidimensional and one-dimensional Gaussian expectation rates including Lemma~\ref{lem:spacing} and the common score for multiple holes (Theorem~\ref{thm:gauss}), and an initial Python~3 finite-control script.
  \item An independent mathematical review pass with \textnormal{OpenAI GPT-6.3 Astra} audited those earlier proofs and finite controls without finding counterexamples to the stated results, supplied the four-vertex quantifier-separation and multiplicity control in Remark~\ref{rem:graph-sharpness}, the McShane finite-sample attainment argument in Lemma~\ref{lem:modulus}, and the metric-star open-ball boundary control in Remark~\ref{rem:boundary-and-uniformity}, clarified the realized-output domination condition in Proposition~\ref{prop:output-transfer}, and added the comparisons with~\cite{Deheuvels1985,LiuYuanZhang2021}.
  \item \textnormal{Google Gemini~4 Carbon} (January~2, 2027) consolidated the audited material into this \texttt{amsart} manuscript, expanded intermediate verifications (separable product-space measurability, geodesic ball propagation, disjoint-edge selection away from unit neighborhoods, all-$s > 0$ regular covering exponents, and left/right inward shell estimates on the Gaussian line), worked on bibliographic locators, and extended and re-executed the deterministic Python~3.12.3 finite controls in Section~\ref{sec:checks}.
  \item A further review and revision with \textnormal{OpenAI Codex (GPT-6.3 Astra, maximum reasoning effort)} (January~2, 2027) checked the arguments and sources, corrected the domain of the infimum comparison, the discrete example, path sharpness, spacing measurability and the derivative hypotheses, and refined the citations, computational descriptions and formal scope. This pass also replayed the Python checks and tested additional finite controls.
\end{itemize}

\emph{Verification and data.} The proofs are analytic. Section~\ref{sec:checks} describes the finite diagnostics, including read-only tests of word identities. No training run or external dataset is needed for the results. The upstream Lean~4.36.0 sources~\cite{GoogleDeepMind2026Hedging,GoogleDeepMind2026MPA} concern the preprints~\cite{Schneider2026,Abdollahpoorrostam2026}. They were inspected as source. No Lean proof is supplied for the new results here.

\section{Deterministic limits without moment assumptions}\label{sec:limit}

To analyze $D_n(L, \lambda)$ through the population measure $\mu$, we extend the inner candidate maximum to unsampled anchors by adjoining each anchor $x$ as its own fallback competitor.

\begin{definition}\label{def:limit-functional}
Fix $L, \lambda > 0$. For any nonempty finite subset $A \subseteq X$ and any $f \in \Lip_L(X)$, define $Q_A^+ f : X \to \R$ and $g_{A, f} : X \to \R$ by
\begin{equation}\label{eq:QA-plus}
  Q_A^+ f(x) = \max\Bigl\{f(x),\ \max_{a \in A} P_f(x, a)\Bigr\},
  \qquad
  g_{A, f}(x) = Q f(x) - Q_A^+ f(x).
\end{equation}
For any Borel probability measure $\nu$ on $X$ write $\nu g = \int_X g \dd\nu$, and define
\begin{equation}\label{eq:TA-Dstar}
  T_{L, \lambda}(A) = \sup_{f \in \Lip_L(X)} \mu g_{A, f},
  \qquad
  D_*(L, \lambda) = \inf_{\substack{\varnothing \ne A \subseteq S \\ A \text{ finite}}} T_{L, \lambda}(A).
\end{equation}
\end{definition}

When $x \in A$, we have $f(x) = P_f(x, x) \le \max_{a \in A} P_f(x, a)$, so $Q_A^+ f(x) = \max_{a \in A} P_f(x, a)$ and hence $D_n(L, \lambda) = \sup_{f \in \Lip_L(X)} \mu_n g_{A_n, f}$. Moreover, $0 \le g_{A, f}(x) \le Q f(x) - f(x) \le M$ for every $x \in X$, so $0 \le T_{L, \lambda}(A) \le M$. For $A\subseteq S$ we also have $0 \le D_*(L, \lambda) \le T_{L, \lambda}(A)$. This restriction matters. On a unit edge $\{0,1\}$ with $\mu=\delta_0$, $L=2$ and $\lambda=1$, the only eligible set is $\{0\}$ and $D_*=1$ by testing $f(y)=2y$. But $T_{2,1}(\{1\})=0$ because the fallback adds $0$ at the only anchor of positive mass.

\begin{lemma}\label{lem:modulus}
Fix $L, \lambda > 0$ and set $\omega(t) = 2 L t + \lambda t^2$ for $t \ge 0$.
\begin{enumerate}
  \item For every $f \in \Lip_L(X)$, every nonempty finite $A \subseteq X$, and all $x, x' \in X$,
  \begin{equation}\label{eq:modulus}
    \abs{Q f(x) - Q f(x')} \le \omega\bigl(d(x, x')\bigr),
    \qquad
    \abs{Q_A^+ f(x) - Q_A^+ f(x')} \le \omega\bigl(d(x, x')\bigr),
  \end{equation}
  and $\abs{g_{A, f}(x) - g_{A, f}(x')} \le 2\omega(d(x, x'))$.
  \item For every $n \ge 1$, the map
  \[
    (x_1, \dots, x_n) \longmapsto
    \sup_{f \in \Lip_L(X)} \frac{1}{n}\sum_{i=1}^n
      \Bigl(Q f(x_i) - \max_{1 \le j \le n} P_f(x_i, x_j)\Bigr)
  \]
  is lower semicontinuous on $X^n$, and $D_n(L, \lambda)$ is an $\mathcal{F}$-measurable random variable. Furthermore, on every realized sample $(x_1, \dots, x_n) \in X^n$, the supremum in~\eqref{eq:def-Dn} is attained by some $f \in \Lip_L(X)$.
  \item If $A, B \subseteq X$ are nonempty finite sets and $\delta > 0$ satisfies $\sup_{a \in A} d(a, B) < \delta$, then $g_{B, f}(x) \le g_{A, f}(x) + 3 L\delta + \lambda\delta^2$ for all $x \in X$ and $f \in \Lip_L(X)$, and consequently
  \begin{equation}\label{eq:TA-replace}
    T_{L, \lambda}(B) \le T_{L, \lambda}(A) + 3 L\delta + \lambda\delta^2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $t = d(x, x')$. For the fallback competitor at $x$, Lipschitz continuity gives $f(x) \le f(x') + L t \le Q_A^+ f(x') + \omega(t)$ and $f(x) \le Q f(x') + \omega(t)$. For any competitor $y \in X$ (or $y = a \in A$ in $Q_A^+ f(x)$) strictly improving on $f(x)$, meaning $P_f(x, y) > f(x)$, we have $L d(x, y) - \lambda d(x, y)^2 > 0$ and thus $d(x, y) < R = L/\lambda$. By the triangle inequality, $d(x', y) \le d(x, y) + t$, so
\begin{align*}
  P_f(x, y) - P_f(x', y)
  &= \lambda\bigl(d(x', y)^2 - d(x, y)^2\bigr)
  \le \lambda\bigl(2 d(x, y) t + t^2\bigr) \\
  &\le \lambda(2 R t + t^2)
  = 2 L t + \lambda t^2
  = \omega(t).
\end{align*}
Taking suprema over $y \in X$ (respectively maxima over $\{x\} \cup A$) and reversing the roles of $x$ and $x'$ proves~\eqref{eq:modulus}; subtracting gives the $2\omega$ modulus for $g_{A, f}$.

(2) For each fixed $f \in \Lip_L(X)$, part~(1) shows that $x_i \mapsto Q f(x_i)$ is continuous on $X$, and $(x_1, \dots, x_n) \mapsto \max_{1 \le j \le n}\allowbreak(f(x_j) - \lambda d(x_i, x_j)^2)$ is continuous on $X^n$. Thus the empirical average for fixed $f$ is continuous on $X^n$, and its pointwise supremum over $f \in \Lip_L(X)$ is lower semicontinuous, hence Borel measurable with respect to $\mathcal{B}(X^n)$. Since $(X, d)$ is separable, $\mathcal{B}(X^n) = \mathcal{B}(X)^{\otimes n}$, so $D_n(L, \lambda)$ is $\mathcal{F}$-measurable. To see finite-sample attainment, fix $(x_1, \dots, x_n) \in X^n$ with distinct set $A = \{x_1, \dots, x_n\}$. Adding constants to $f$ leaves every gap unchanged, so we may restrict the vector $p = (f(a))_{a \in A}$ to the nonempty compact polytope
\[
  \Pi = \bigl\{p \in \R^A : p_{x_1} = 0,\ \abs{p_a - p_b} \le L d(a, b) \text{ for all } a, b \in A\bigr\}.
\]
By the McShane extension formula \cite{McShane1934}, $f_p(y) = \min_{a \in A}(p_a + L d(y, a))$ belongs to $\Lip_L(X)$, restricts to $p$ on $A$, and dominates every $f \in \Lip_L(X)$ satisfying $f|_A = p$, by the Lipschitz inequalities. Indeed the finite minimum is $L$-Lipschitz, and at $a$ every term is at least $p_a$, with equality for the term indexed by $a$. Thus $Q f(x_i) \le Q f_p(x_i)$ while $\max_{a \in A} P_f(x_i, a) = \max_{a \in A} P_{f_p}(x_i, a)$. Because $\sup_{y \in X}\abs{f_p(y) - f_q(y)} \le \max_{a \in A}\abs{p_a - q_a}$, the objective
\[
  p \longmapsto \frac{1}{n}\sum_{i=1}^n \Bigl(Q f_p(x_i) - \max_{a \in A} P_{f_p}(x_i, a)\Bigr)
\]
is continuous on $\Pi$ and attains its maximum.

(3) Fix $x \in X$ and $f \in \Lip_L(X)$. If $Q_A^+ f(x) = f(x)$, then $Q_A^+ f(x) \le Q_B^+ f(x)$. Otherwise $Q_A^+ f(x) = P_f(x, a) > f(x)$ for some $a \in A$, which forces $d(x, a) < R$. Pick $b \in B$ with $d(a, b) < \delta$. Then $f(a) - f(b) < L\delta$ and $d(x, b)^2 - d(x, a)^2 < 2 d(x, a)\delta + \delta^2 < 2 R\delta + \delta^2$, whence
\[
  Q_A^+ f(x) - Q_B^+ f(x)
  \le P_f(x, a) - P_f(x, b)
  < L\delta + \lambda(2 R\delta + \delta^2)
  = 3 L\delta + \lambda\delta^2.
\]
Thus $g_{B, f}(x) \le g_{A, f}(x) + 3 L\delta + \lambda\delta^2$. Integrating against $\mu$ and taking $\sup_{f \in \Lip_L(X)}$ gives~\eqref{eq:TA-replace}. Applying this bound in both directions to two $n$-tuples with corresponding coordinates at distance $<\delta$ proves that $T_{L,\lambda}(A_n)$ is a continuous function of the tuple, hence measurable.
\end{proof}

\begin{theorem}\label{thm:limit}
Let $(X, d)$ be a nonempty separable metric space and $\mu$ a Borel probability measure on $X$ with support $S = \supp\mu$.
\begin{enumerate}
  \item There exists a single event $\Omega_0 \in \mathcal{F}$ with $\Prob(\Omega_0) = 1$, independent of $L$ and $\lambda$, on which
  \[
    \lim_{n \to \infty} D_n(L, \lambda) = D_*(L, \lambda)
    \qquad \text{for every } L > 0 \text{ and } \lambda > 0.
  \]
  \item For each fixed pair $L, \lambda > 0$ and every $1 \le q < \infty$,
  \[
    \lim_{n \to \infty} \E\bigl[\abs{D_n(L, \lambda) - D_*(L, \lambda)}^q\bigr] = 0.
  \]
  \item For each fixed $L, \lambda, \varepsilon > 0$, there exist constants $C_\varepsilon, c_\varepsilon > 0$ (depending on $(X, d)$, $\mu$, $L$, $\lambda$, and $\varepsilon$) such that for all $n \ge 1$,
  \begin{equation}\label{eq:exp-tail}
    \Prob\bigl\{\abs{D_n(L, \lambda) - D_*(L, \lambda)} > \varepsilon\bigr\}
    \le C_\varepsilon e^{-c_\varepsilon n}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a countable dense subset $\{z_m\}_{m \ge 1}$ of $S$. For each integer $k \ge 1$, the open balls $\{B(z_m, 1/k)\}_{m \ge 1}$ cover $S$, and $\mu(S) = 1$, so we may pick an integer $m_k \ge 1$ with $\mu(\bigcup_{m=1}^{m_k} B(z_m, 1/k)) \ge 1 - 1/k$. Disjointize these balls in order by setting
\begin{align*}
  C_{k, j} &= B(z_j, 1/k) \setminus \bigcup_{i=1}^{j-1} B(z_i, 1/k) \quad (1 \le j \le m_k), \\
  C_{k, 0} &= X \setminus \bigcup_{j=1}^{m_k} B(z_j, 1/k).
\end{align*}
Then $\{C_{k, 0}, C_{k, 1}, \dots, C_{k, m_k}\}$ is a finite Borel partition of $X$ with $\mu(C_{k, 0}) \le 1/k$ and $\diam(C_{k, j}) \le 2/k$ for $1 \le j \le m_k$. Choose a representative $c_{k, j} \in C_{k, j}$ whenever $C_{k, j} \ne \varnothing$.

Define $\Omega_0 \in \mathcal{F}$ as the intersection of three events independent of $(L, \lambda)$: (i)~the support event $\bigcap_{n=1}^\infty \{X_n \in S\}$, of probability one since $\mu(S) = 1$; (ii)~the density event $\bigcap_{m, r = 1}^\infty \bigcup_{n=1}^\infty \{X_n \in B(z_m, 1/r)\}$, of probability one because $\mu(B(z_m, 1/r)) > 0$ for every $z_m \in S$; and (iii)~the intersection over all $k \ge 1$ and $0 \le j \le m_k$ of the events $\{\mu_n(C_{k, j}) \to \mu(C_{k, j})\}$, of probability one by the strong law of large numbers on countably many bounded indicators. Hence $\Prob(\Omega_0) = 1$.

Now fix arbitrary $L, \lambda > 0$. On each nonempty cell $C_{k, j}$ ($1 \le j \le m_k$), Lemma~\ref{lem:modulus}(1) gives $\abs{g_{A, f}(x) - g_{A, f}(c_{k, j})} \le 2\omega(2/k)$ for every nonempty finite $A \subseteq X$ and $f \in \Lip_L(X)$, while $0 \le g_{A, f} \le M$ everywhere. Comparing $g_{A, f}$ with $g_{A, f}(c_{k, j})$ on $C_{k, 1}, \dots, C_{k, m_k}$ under both $\mu_n$ and $\mu$ yields
\begin{equation}\label{eq:partition-err}
  \begin{aligned}
    \sup_{\substack{\varnothing \ne A \subseteq X \text{ finite} \\ f \in \Lip_L(X)}}
    \abs{(\mu_n - \mu) g_{A, f}}
    &\le 4\omega(2/k) + M\bigl(\mu_n(C_{k, 0}) + \mu(C_{k, 0})\bigr) \\
    &\quad + M\sum_{j=1}^{m_k} \abs{\mu_n(C_{k, j}) - \mu(C_{k, j})}.
  \end{aligned}
\end{equation}
Since $\abs{D_n(L, \lambda) - T_{L, \lambda}(A_n)} \le \sup_{f \in \Lip_L(X)} \abs{(\mu_n - \mu) g_{A_n, f}}$, evaluating~\eqref{eq:partition-err} on $\Omega_0$ gives $\limsup_{n \to \infty} \abs{D_n(L, \lambda) - T_{L, \lambda}(A_n)} \le 4\omega(2/k) + 2 M / k$ for every $k \ge 1$, and letting $k \to \infty$ yields $D_n(L, \lambda) - T_{L, \lambda}(A_n) \to 0$ on $\Omega_0$.

Furthermore, on $\Omega_0$ we have $A_n \subseteq S$ for all $n \ge 1$, so $T_{L, \lambda}(A_n) \ge D_*(L, \lambda)$. Given any nonempty finite $A \subseteq S$ and $\delta > 0$, density of $\bigcup_{n \ge 1} A_n$ in $S$ on $\Omega_0$ and monotonicity $A_n \subseteq A_{n+1}$ imply that $\sup_{a \in A} d(a, A_n) < \delta$ for all sufficiently large $n$. By~\eqref{eq:TA-replace}, $\limsup_{n \to \infty} T_{L, \lambda}(A_n) \le T_{L, \lambda}(A) + 3 L\delta + \lambda\delta^2$. Sending $\delta \downarrow 0$ and taking the infimum over finite $A \subseteq S$ proves $T_{L, \lambda}(A_n) \to D_*(L, \lambda)$ and hence $D_n(L, \lambda) \to D_*(L, \lambda)$ on $\Omega_0$, proving~(1).

For~(2), $0 \le D_n(L, \lambda), D_*(L, \lambda) \le M$ implies $\abs{D_n - D_*}^q \le M^q$, so dominated convergence yields $L^q$ convergence.

For~(3), fix $\varepsilon > 0$ and choose $k \ge 1$ so large that $4\omega(2/k) + 2 M / k \le \varepsilon / 4$. Because $\mu(C_{k, 0}) \le 1/k$, the right-hand side of~\eqref{eq:partition-err} is at most $\varepsilon/4 + M\sum_{j=0}^{m_k} \abs{\mu_n(C_{k, j}) - \mu(C_{k, j})}$. By Hoeffding's inequality \cite[Theorem~2, p.~16]{Hoeffding1963} applied to each indicator $\ind_{C_{k, j}}$ and a union bound over $0 \le j \le m_k$,
\[
  \Prob\Bigl\{\abs{D_n - T_{L, \lambda}(A_n)} > \frac{\varepsilon}{2}\Bigr\}
  \le 2(m_k + 1)\exp\Bigl(-\frac{n\varepsilon^2}{8 M^2(m_k + 1)^2}\Bigr).
\]
Since $\Prob(A_n \subseteq S) = 1$, on $\{\abs{D_n - T_{L, \lambda}(A_n)} \le \varepsilon/2\} \cap \{A_n \subseteq S\}$ we already have $D_n \ge T_{L, \lambda}(A_n) - \varepsilon/2 \ge D_* - \varepsilon/2$. For the upper deviation, choose a nonempty finite $A \subseteq S$ with $T_{L, \lambda}(A) \le D_* + \varepsilon/4$ and $\delta > 0$ with $3 L\delta + \lambda\delta^2 \le \varepsilon/4$. Set $p_* = \min_{a \in A} \mu(B(a, \delta)) > 0$. If $A_n$ meets $B(a, \delta)$ for every $a \in A$, then~\eqref{eq:TA-replace} gives $T_{L, \lambda}(A_n) \le D_* + \varepsilon/2$; the probability of missing at least one such ball is at most $\sum_{a \in A} (1 - \mu(B(a, \delta)))^n \le \abs{A} e^{-p_* n}$. Combining the two bounds proves~\eqref{eq:exp-tail}.
\end{proof}

\begin{remark}\label{rem:ui-and-scale}
Uniform integrability in Theorem~\ref{thm:limit}(2) relies on bounding the \emph{difference} $Q f(X_i) - \max_{a \in A_n} P_f(X_i, a) \in [0, M]$ at a \emph{fixed} scale:
\begin{enumerate}
  \item On $X=\Z_{\ge 0}$ with Euclidean metric take $\mu(\{k\})=6/(\pi^2(k+1)^2)$ and $f(k)=Lk$. Then $Q f(X_1)=L X_1+\max_{j\in\Z_{\ge 0}} h(j)$, since negative displacements cannot improve the payoff. The added constant can be strictly below $M$ (it is zero when $L=\lambda$). Both $Qf(X_1)$ and the sample maximum dominate $L X_1$, of infinite mean. The law has full support and bounded sets are finite, so Corollary~\ref{cor:geodesic}(1) and Theorem~\ref{thm:limit}(2) give $D_n\to0$ in every finite $L^q$, $q\ge1$.
  \item On the two-point space $X = \{0, 1\}$ with $d(0, 1) = 1$ and $\mu(\{0\}) = \mu(\{1\}) = 1/2$, take varying parameters $L_n = 2^n$ and $\lambda_n = 2^{n-1}$ (keeping $R_n = L_n/\lambda_n = 2$ fixed). Whenever $A_n = \{0, 1\}$ we have $D_n(L_n, \lambda_n) = 0$, whereas on the two constant samples $(0, \dots, 0)$ and $(1, \dots, 1)$ (total probability $2^{1-n}$) the score $f(y) = L_n d(y, A_n)$ attains $D_n(L_n, \lambda_n) = L_n - \lambda_n = 2^{n-1}$. By Borel--Cantelli, $D_n(L_n, \lambda_n) = 0$ eventually almost surely, yet $\E[D_n(L_n, \lambda_n)] = 2^{1-n} \cdot 2^{n-1} = 1$ for every $n \ge 1$.
\end{enumerate}
\end{remark}

\section{The fixed-scale radius and support criterion}\label{sec:criterion}

We now characterize the exact zero set of $D_*(L, \lambda)$ at fixed parameters.

\begin{theorem}\label{thm:criterion}
Fix $L, \lambda > 0$ and set $R = L/\lambda$. Then $D_*(L, \lambda) = 0$ if and only if for every $x \in S$ and every $0 < s < R$, the closed ball $\ball(x, s)$ in $X$ satisfies $\ball(x, s) \subseteq S$ and is totally bounded.
\end{theorem}

\begin{proof}
Suppose first that $\ball(x, s) \subseteq S$ and $\ball(x, s)$ is totally bounded for every $x \in S$ and $0 < s < R$. Work on a fixed sample path in the probability-one event $\Omega_0$ of Theorem~\ref{thm:limit}(1), so $A_n \subseteq S$ for all $n \ge 1$ and $\bigcup_{n \ge 1} A_n$ is dense in $S$. Fix $x \in S$ and $\varepsilon > 0$. Because $h(t) = L t - \lambda t^2$ is continuous with $h(R) = 0$ and decreases on $[H, R]$, we can choose $s \in [H, R)$ with $\max_{s \le t \le R} h(t) = h(s) \le \varepsilon$, and choose $\delta > 0$ with $3 L\delta + \lambda\delta^2 \le \varepsilon$. Total boundedness of $\ball(x, s) \subseteq S$, density of $\bigcup_{n \ge 1} A_n$ in $S$, and monotonicity $A_n \subseteq A_{n+1}$ give an index $N \ge 1$ such that $\sup_{y \in \ball(x, s)} d(y, A_n) < \delta$ for all $n \ge N$. For any $n \ge N$, $f \in \Lip_L(X)$, and $y \in X$:
\begin{itemize}
  \item if $d(x, y) \ge R$, then $P_f(x, y) \le f(x) \le Q_{A_n}^+ f(x)$;
  \item if $s < d(x, y) < R$, then $P_f(x, y) \le f(x) + h(d(x, y)) \le Q_{A_n}^+ f(x) + \varepsilon$;
  \item if $d(x, y) \le s$, then either $P_f(x, y) \le f(x) \le Q_{A_n}^+ f(x)$ or $d(x, y) < R$, and picking $a \in A_n$ with $d(y, a) < \delta$ yields $P_f(x, y) \le P_f(x, a) + 3 L\delta + \lambda\delta^2 \le Q_{A_n}^+ f(x) + \varepsilon$.
\end{itemize}
Thus $\Phi_n(x) := \sup_{f \in \Lip_L(X)} g_{A_n, f}(x) \to 0$ for every $x \in S$. By Lemma~\ref{lem:modulus}(1), each $\Phi_n$ is continuous on $X$ with $0 \le \Phi_n \le M$. Since $\mu(S) = 1$, dominated convergence gives
\[
  0 \le D_*(L, \lambda) \le T_{L, \lambda}(A_n)
  = \sup_{f \in \Lip_L(X)} \int_S g_{A_n, f} \dd\mu
  \le \int_S \Phi_n \dd\mu \longrightarrow 0,
\]
proving $D_*(L, \lambda) = 0$.

Conversely, suppose first that there exist $x_0 \in S$, $0 < s < R$, and $y \in \ball(x_0, s) \setminus S$. Because $S$ is closed and nonempty, $a := d(y, S)$ satisfies $0 < a \le d(y, x_0) \le s < R$. Then $a^2 < R a$, so we may choose $\eta > 0$ small enough that $c_0 := L a - \lambda(a + 2\eta)^2 = \lambda(R a - (a + 2\eta)^2) > 0$, and choose $z \in S$ with $d(y, z) < a + \eta$. Consider $f(w) = L d(w, S) \in \Lip_L(X)$. For every nonempty finite $A \subseteq S$ and every $x \in S$, the function $f$ vanishes on $\{x\} \cup A \subseteq S$, so $Q_A^+ f(x) = 0$. On the other hand, for every $x \in B(z, \eta)$, we have $d(x, y) < a + 2\eta$ and hence $Q f(x) \ge P_f(x, y) = L a - \lambda d(x, y)^2 > c_0$. Since $z \in S$ and $\mu(S) = 1$, we obtain $T_{L, \lambda}(A) \ge c_0 \mu(B(z, \eta)) > 0$ uniformly in $A$, so $D_*(L, \lambda) > 0$.

Suppose finally that $\ball(x_0, s) \subseteq S$ for some $x_0 \in S$ and $0 < s < R$, but $\ball(x_0, s)$ is not totally bounded. Greedy selection then produces an infinite subset $Y \subseteq \ball(x_0, s) \subseteq S$ and $\delta > 0$ such that $d(y, y') \ge \delta$ for all distinct $y, y' \in Y$. Define
\begin{equation}\label{eq:rho-inf}
  \rho = \inf\bigl\{t > 0 : \ball(z, t) \cap Y \text{ is infinite for some } z \in S\bigr\}.
\end{equation}
Testing $z = x_0$ and $t = s$ shows $\rho \le s < R$. Conversely, for $0 < t < \delta/2$ and any $z \in S$, any two points in $\ball(z, t) \cap Y$ lie within distance $2 t < \delta$ and therefore coincide, so $\rho \ge \delta/2 > 0$. Because $L\rho - \lambda\rho^2 > 0$, we can fix $0 < \eta < \rho$ sufficiently small that
\[
  c := L(\rho - \eta) - \lambda(\rho + 2\eta)^2 > L\eta.
\]
By definition of $\rho$, there exists $z \in S$ such that $\ball(z, \rho + \eta) \cap Y$ is infinite, whereas $\ball(u, \rho - \eta) \cap Y$ is finite for every $u \in S$. Now let $A \subseteq S$ be any nonempty finite set and put $F = A \cup \{z\} \subseteq S$. Since $A \subseteq F$, we have $Q_A^+ f \le Q_F^+ f$ and thus $T_{L, \lambda}(A) \ge T_{L, \lambda}(F)$. Because $F$ is finite, $\bigcup_{u \in F} (\ball(u, \rho - \eta) \cap Y)$ is finite, so we can select $y \in \ball(z, \rho + \eta) \cap Y$ with $d(y, F) > \rho - \eta$. Define $f(w) = L d(w, F) \in \Lip_L(X)$. For every $x \in B(z, \eta)$, we have $f(u) = 0$ on $F$ and $0 \le f(x) \le L d(x, z) < L\eta$, so $Q_F^+ f(x) = f(x) < L\eta$, while $d(x, y) < \rho + 2\eta$ gives $Q f(x) \ge P_f(x, y) > L(\rho - \eta) - \lambda(\rho + 2\eta)^2 = c$. Consequently
\[
  T_{L, \lambda}(A)
  \ge T_{L, \lambda}(F)
  \ge \int_{B(z, \eta)} g_{F, f} \dd\mu
  \ge (c - L\eta)\mu\bigl(B(z, \eta)\bigr)
  > 0
\]
independently of $A$, whence $D_*(L, \lambda) \ge (c - L\eta)\mu(B(z, \eta)) > 0$.
\end{proof}

\begin{corollary}\label{cor:geodesic}
Let $(X, d)$ be a nonempty separable metric space and $\mu$ a Borel probability measure on $X$ with support $S$.
\begin{enumerate}
  \item If $S = X$, then $D_*(L, \lambda) = 0$ for every $L, \lambda > 0$ if and only if every bounded subset of $X$ is totally bounded (equivalently, $(X, d)$ is proper when $(X, d)$ is complete).
  \item If $(X, d)$ is a geodesic metric space and $D_*(L, \lambda) = 0$ for at least one pair $L, \lambda > 0$, then $S = X$, every bounded subset of $X$ is totally bounded, and $D_*(L', \lambda') = 0$ for all $L', \lambda' > 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(1) is immediate from Theorem~\ref{thm:criterion} upon varying $R = L/\lambda \in (0, \infty)$. For~(2), suppose $D_*(L, \lambda) = 0$ with $R = L/\lambda > 0$ and fix $x_0 \in S$. Given any $y \in X$, subdivide an isometric geodesic from $x_0$ to $y$ into steps of length at most $R/2$; inductive application of $\ball(z, R/2) \subseteq S$ shows $y \in S$, so $S = X$. Next put $a = R/4$. By Theorem~\ref{thm:criterion}, $\ball(z, a)$ and $\ball(z, 2a)$ are totally bounded for every $z \in X$. Suppose inductively that $\ball(x, m a)$ is totally bounded for some integer $m \ge 1$, and cover it by finitely many open balls $B(z_1, a), \dots, B(z_N, a)$. For any $y \in \ball(x, (m + 1)a)$, either $d(x, y) \le m a$ (so $y \in \ball(z_j, 2a)$ for some $j$), or $m a < d(x, y) \le (m + 1)a$, in which case the point $w$ at distance $m a$ from $x$ along a geodesic from $x$ to $y$ lies in $B(z_j, a)$ for some $j$ and satisfies $d(w, y) \le a$, placing $y$ in $\ball(z_j, 2a)$. Hence $\ball(x, (m + 1)a) \subseteq \bigcup_{j=1}^N \ball(z_j, 2a)$ is totally bounded, and part~(1) completes the proof.
\end{proof}

\begin{remark}\label{rem:boundary-and-uniformity}
The next examples distinguish the endpoint conditions and the role of the supremum over scores.
\begin{enumerate}
  \item \emph{Support inclusion at $s = R$.} On $X = \{0, R\}$ with $d(0, R) = R$ and $\mu = \delta_0$, we have $S = \{0\}$, $\ball(0, R) \not\subseteq S$, and $D_n(L, \lambda) = 0$ identically because $P_f(0, R) \le f(0) + L R - \lambda R^2 = f(0)$.
  \item \emph{Open ball $B(x, R)$ versus closed balls $\ball(x, s)$ for $s < R$.} Let $X = \{o\} \cup \{y_j : j \ge 1\}$ carry the tree metric $d(o, y_j) = R(1 - (j + 1)^{-1})$ and $d(y_j, y_k) = d(o, y_j) + d(o, y_k)$ ($j \ne k$), with $\mu(\{o\}) = 1/2$ and $\mu(\{y_j\}) = 2^{-j-1}$ ($S = X$). For every $0 < s < R$, $\ball(o, s) = \{o\} \cup \{y_j : j + 1 \le (1 - s/R)^{-1}\}$ is finite, and since $d(y_j, y_k) \ge \frac{7}{6}R > s$ for $j \ne k$, every $\ball(y_j, s) \subseteq \{y_j, o\}$ is finite. Thus $D_*(L, \lambda) = 0$ by Theorem~\ref{thm:criterion}, even though the open limiting ball $B(o, R) = X$ contains the infinite $R$-separated set $\{y_j : j \ge 1\}$ and is not totally bounded.
  \item \emph{Uniformity over scores.} Under full support $S = X$ on any separable space, each \emph{fixed} $f \in \Lip_L(X)$ satisfies $g_{A_n, f}(x) \to 0$ pointwise on $\Omega_0$ and hence $\mu_n g_{A_n, f} \to 0$ by~\eqref{eq:partition-err} and dominated convergence, without any total-boundedness assumption. By contrast, on a countably infinite set $X$ with $d(x, y) = 1$ ($x \ne y$) and $\mu(\{x\}) > 0$ for all $x \in X$, every finite sample misses some point, and for $L > \lambda$ the batch-dependent score $f_n = L d(\cdot, A_n)$ yields $D_n(L, \lambda) = L - \lambda > 0$ for all $n \ge 1$.
\end{enumerate}
\end{remark}

\section{Shell thresholds on countable unit graphs}\label{sec:graph}

Let $X$ be the vertex set of a connected, countable (finite or countably infinite), undirected graph equipped with its shortest-path metric $d$ in which every edge has unit length. For integers $j \ge 1$, define the radial payoff increments and positive-increment shell radius
\begin{equation}\label{eq:graph-shells}
  \Delta_j = h(j) - h(j - 1) = L - (2 j - 1)\lambda,
  \qquad
  K = \#\{j \ge 1 : \Delta_j > 0\}.
\end{equation}
Notice that $\Delta_1 > \Delta_2 > \dots$, so $\{j \ge 1 : \Delta_j > 0\} = \{1, \dots, K\}$ when $K \ge 1$, and boundary ties $\Delta_j = 0$ add no shell: $K = 0$ for $L \le \lambda$, and $K = 1$ for $\lambda < L \le 3\lambda$. For any nonempty finite set $A \subseteq X$ and $x \in X$, write $r_A(x) = d(x, X \setminus A)$, with $r_X(x) = \infty$; for $A = A_n$ abbreviate $r(x) = r_{A_n}(x)$ and $\mu_n(x) = \mu_n(\{x\})$.

\begin{theorem}\label{thm:graph}
On any connected countable undirected unit graph $(X, d)$, every sample satisfies
\begin{equation}\label{eq:graph-sandwich}
  \sum_{\substack{x \in A_n \\ r(x) \le K}} \mu_n(x)\,\Delta_{r(x)}
  \ \le\ D_n(L, \lambda) \ \le\
  \sum_{\substack{x \in A_n \\ r(x) \le K}} \mu_n(x)\,\bigl(h(K) - h(r(x) - 1)\bigr).
\end{equation}
In particular:
\begin{enumerate}
  \item If $L \le \lambda$, then $D_n(L, \lambda) = 0$ identically.
  \item If $\lambda < L \le 3\lambda$, then
  \begin{equation}\label{eq:first-shell}
    D_n(L, \lambda) = (L - \lambda)\,\mu_n\bigl\{x \in X : \text{some neighbor of } x \text{ is absent from } A_n\bigr\}.
  \end{equation}
  \item If $L > \lambda$, then $D_n(L, \lambda) \to 0$ almost surely if and only if the graph is locally finite and $\mu$ has full support $S = X$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $f \in \Lip_L(X)$, $x \in A_n$ (so $r(x) \ge 1$), and $y \in X$ at integer distance $m = d(x, y) \ge 0$. Along a shortest path $x = v_0, v_1, \dots, v_m = y$, each step satisfies $P_f(x, v_j) - P_f(x, v_{j-1}) \le L - (2 j - 1)\lambda = \Delta_j$, with $\Delta_j \le 0$ for all $j > K$. If $r(x) > K$, then $m' := \min(m, K) < r(x)$ implies $v_{m'} \in A_n$ and $P_f(x, y) \le P_f(x, v_{m'}) \le \max_{a \in A_n} P_f(x, a)$, so the gap at $x$ vanishes. If $1 \le r(x) \le K$, put $s = r(x) - 1 < r(x)$. When $m \le s$, we have $y \in A_n$ and $P_f(x, y) - \max_{a \in A_n} P_f(x, a) \le 0 < h(K) - h(s)$; when $m \ge r(x)$, vertex $v_s$ lies in $A_n$ and
\[
  P_f(x, y) - P_f(x, v_s)
  \le \sum_{j = s + 1}^m \Delta_j
  \le \sum_{j = s + 1}^K \Delta_j
  = h(K) - h\bigl(r(x) - 1\bigr).
\]
Averaging against $\mu_n$ and taking $\sup_{f \in \Lip_L(X)}$ establishes the upper bound in~\eqref{eq:graph-sandwich}.

For the lower bound, if $A_n = X$ or $K = 0$ the sum is empty and $D_n \ge 0$ holds trivially. Assume $A_n \ne X$ and $K \ge 1$. Because $r(\cdot) = d(\cdot, X \setminus A_n)$ is $1$-Lipschitz, the single function $f(w) = -L r(w)$ belongs to $\Lip_L(X)$. Fix $x \in A_n$ with $r := r(x) \le K$. Every absent vertex $y \in X \setminus A_n$ has $f(y) = 0$ and $d(x, y) \ge r$, with equality at a nearest absent vertex $y_*$, so $\max_{y \in X \setminus A_n} P_f(x, y) = -\lambda r^2$. Every sampled vertex $a \in A_n$ at distance $j = d(x, a) \ge 0$ satisfies $r(a) \ge 1$ and $r(a) \ge r - j$, hence
\[
  P_f(x, a)
  \le -L\max(1, r - j) - \lambda j^2
  =: \psi(j).
\]
For $j \ge r - 1$, $\psi(j) = -L - \lambda j^2$ decreases strictly from $\psi(r - 1) = -L - \lambda(r - 1)^2$; for $0 \le j \le r - 1$, $\psi(j) = -L r + h(j)$ increases strictly with $j$ because $r - 1 < K$. Moreover, the predecessor $a_* \in A_n$ of $y_*$ along a shortest path from $x$ to $y_*$ has $d(x, a_*) = r - 1$ and $r(a_*) = 1$, attaining $\max_{a \in A_n} P_f(x, a) = \psi(r - 1) = -L - \lambda(r - 1)^2 < -\lambda r^2$ (since $-\lambda r^2 - \psi(r - 1) = \Delta_r > 0$). Thus $Q f(x) = -\lambda r^2$ and $Q f(x) - \max_{a \in A_n} P_f(x, a) = \Delta_{r(x)}$ for every $x \in A_n$ with $r(x) \le K$, while anchors with $r(x) > K$ contribute nonnegatively (in fact zero). Averaging against $\mu_n$ proves the lower bound in~\eqref{eq:graph-sandwich}.

Claims~(1) and~(2) follow immediately from $K = 0$ (for $L \le \lambda$) and $K = 1$ with $\Delta_1 = h(1) - h(0) = L - \lambda$ and $\{x \in A_n : r(x) = 1\} = \{x \in A_n : \ball(x, 1) \not\subseteq A_n\}$ (for $\lambda < L \le 3\lambda$). For~(3), if $L > \lambda$ then $R = L/\lambda > 1$, so we may apply Theorem~\ref{thm:criterion} at $s = 1 \in (0, R)$. Because distinct vertices have distance at least $1$, a subset of $X$ is totally bounded if and only if it is finite. Hence $D_*(L, \lambda) = 0$ implies that $\ball(x, 1) \subseteq S$ is finite for every $x \in S$; nonemptiness of $S$ and connectivity force $S = X$ by induction on graph distance, and finiteness of $\ball(x, 1)$ for all $x \in X$ is local finiteness. Conversely, if $S = X$ and $X$ is locally finite, induction on integer radius shows that $\ball(x, m)$ is finite for every $x \in X$ and $m \ge 0$, so every $\ball(x, s)$ ($0 < s < R$) is finite and contained in $S$, giving $D_*(L, \lambda) = 0$ and $D_n(L, \lambda) \to 0$ almost surely by Theorem~\ref{thm:limit}(1).
\end{proof}

\begin{remark}\label{rem:graph-sharpness}
Both bounds in~\eqref{eq:graph-sandwich} are sharp for the worst gap at one anchor. The shared-score loss in~\eqref{eq:def-Dn} can be strictly smaller than the average of these worst gaps.
\begin{enumerate}
  \item On the unit path $\{0,\ldots,m\}$ take $A=\{0,\ldots,r-1\}$ with $1\le r\le K$ and $m\ge r$. Then $r_A(0)=r$. For $m=K$, the score $f(j)=Lj$ attains $h(K)-h(r-1)$ at anchor $0$. For $m=r$, the sole absent point $r$ can improve on its sampled predecessor by at most $\Delta_r$ and the same score attains that increment.
  \item On an arbitrary metric space $(X, d)$, the worst gap at a \emph{single} anchor $x \in A$ with $A$ finite satisfies
  \begin{equation}\label{eq:single-anchor}
    \sup_{f \in \Lip_L(X)} \Bigl(Q f(x) - \max_{a \in A} P_f(x, a)\Bigr)
    = \sup_{y \in X} \min_{a \in A} \bigl(L d(a, y) + \lambda d(x, a)^2 - \lambda d(x, y)^2\bigr),
  \end{equation}
  using $f(y) - f(a) \le L d(a, y)$ for the upper bound and $f_y = -L d(\cdot, y)$ for the lower bound.
  \item On the four-vertex unit path $\{0, 1, 2, 3\}$ at $L = 4$ and $\lambda = 1$ ($K = 2$), take the two-point batch $(X_1, X_2) = (0, 3)$, so $A_2 = \{0, 3\}$. By~\eqref{eq:single-anchor}, the separate single-anchor maxima at $0$ and $3$ both equal $4$, averaging to $4$. For any \emph{common} $4$-Lipschitz score $f$, however, if $f(3) \ge f(0)$ then $f(1) \le f(0) + 4 \le f(3) + 4$ forces $P_f(3, 1) = f(1) - 4 \le f(3)$, while $P_f(3, 2) = f(2) - 1 \le f(3) + 3$ and $P_f(3, 0) \le f(3) - 9$, so anchor $3$ has gap at most $3$ and anchor $0$ has gap at most $4$ (symmetrically if $f(0) \ge f(3)$). The $4$-Lipschitz score $(f(0), f(1), f(2), f(3)) = (0, 4, 8, 4)$ attains gaps $(4, 3)$, proving $D_2(4, 1) = 7/2 < 4$. For the three-point batch $(X_1, X_2, X_3) = (0, 0, 3)$ with the same candidate set $A_3 = \{0, 3\}$, the same bound yields $D_3(4, 1) = \frac{2}{3}\cdot 4 + \frac{1}{3}\cdot 3 = 11/3$, demonstrating sensitivity to anchor multiplicities.
\end{enumerate}
\end{remark}

\section{Local occupancy and arbitrarily slow convergence}\label{sec:slow}

Continue on a connected countable undirected unit graph $(X, d)$ and assume $K \ge 1$ (that is, $L > \lambda$). For each vertex $x \in X$, define its punctured $K$-ball $N_x = \ball(x, K) \setminus \{x\}$ and the empirical incomplete-ball frequency
\[
  B_n = \mu_n\bigl\{x \in X : N_x \not\subseteq A_n\bigr\}.
\]
Because $1 \le r(x) \le K$ holds for $x \in A_n$ if and only if $N_x \not\subseteq A_n$, and $0 < \Delta_K \le \Delta_r \le h(K) - h(r - 1) \le h(K)$ for $1 \le r \le K$, Theorem~\ref{thm:graph} gives $\Delta_K B_n \le D_n(L, \lambda) \le h(K) B_n$ deterministically.

\begin{proposition}\label{prop:occupancy}
Let $(X, d)$ be a connected countable undirected unit graph and fix $L > \lambda > 0$ ($K \ge 1$). Adopt the convention $0^0 = 1$ when $n = 1$.
\begin{enumerate}
  \item Almost surely,
  \[
    \lim_{n \to \infty} B_n
    = \mu\bigl\{x \in X : N_x \text{ is infinite or } N_x \not\subseteq S\bigr\}.
  \]
  \item If $(X, d)$ is locally finite, then for every $n \ge 1$,
  \begin{equation}\label{eq:occ}
    \E[B_n] = \sum_{x : \mu(\{x\}) > 0} \mu(\{x\})
      \sum_{\varnothing \ne J \subseteq N_x} (-1)^{\abs{J} + 1}\bigl(1 - \mu(J)\bigr)^{n - 1}.
  \end{equation}
  \item Without any local-finiteness or bounded-degree assumption, set $s_{x, n} = \sum_{y \in N_x} (1 - \mu(\{y\}))^{n - 1} \in [0, \infty]$ for $x \in X$. Then for every $n \ge 1$,
  \begin{equation}\label{eq:occ-pos}
    \frac{\Delta_K}{2}\sum_{x \in X} \mu(\{x\})\min(1, s_{x, n})
    \le \E\bigl[D_n(L, \lambda)\bigr]
    \le h(K)\sum_{x \in X} \mu(\{x\})\min(1, s_{x, n}).
  \end{equation}
  \item On the integer ray $X = \Z_{\ge 0}$ with unit edges between $j$ and $j + 1$ and geometric weights $\mu(\{j\}) = 2^{-j - 1}$ ($j \ge 0$), one has $\E[D_n(L, \lambda)] \asymp 1/n$ as $n \to \infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $E_{\mathrm{bad}} = \{x \in S : N_x \text{ is infinite or } N_x \not\subseteq S\}$. On the discrete metric space $(X, d)$, every $y \in S$ has $\mu(\{y\}) = \mu(B(y, 1/2)) > 0$, so on $\Omega_0$ we have $A_n \subseteq S$ for all $n$ and every $y \in S$ belongs to $A_n$ for all sufficiently large $n$. Hence $\ind_{\{N_x \not\subseteq A_n\}} = 1$ for all $n$ whenever $x \in E_{\mathrm{bad}}$, and $\ind_{\{N_x \not\subseteq A_n\}} \to 0$ whenever $x \in S \setminus E_{\mathrm{bad}}$. For each $\varepsilon=1/k$, $k\ge1$, pick a finite $F \subseteq S$ with $\mu(S \setminus F) \le \varepsilon$. Eventually on $\Omega_0$, every $x \in F \setminus E_{\mathrm{bad}}$ satisfies $N_x \subseteq A_n$, so $\mu_n(E_{\mathrm{bad}}) \le B_n \le \mu_n(E_{\mathrm{bad}}) + \mu_n(S \setminus F)$. Applying the strong law of large numbers to $E_{\mathrm{bad}}$ and $S \setminus F$ and sending $\varepsilon \downarrow 0$ proves~(1).

(2)--(3) By exchangeability and $x \notin N_x$,
\[
  \E[B_n] = \Prob(N_{X_1} \not\subseteq A_n)
  = \sum_{x : \mu(\{x\}) > 0} \mu(\{x\})\Prob\bigl(N_x \not\subseteq \{X_2, \dots, X_n\}\bigr).
\]
When $N_x$ is finite, inclusion--exclusion over the events $\{y \notin \{X_2, \dots, X_n\}\}$ ($y \in N_x$) yields~\eqref{eq:occ} (including $n = 1$ under $0^0 = 1$). Still for finite $N_x$, put $I_y = \ind_{\{y \notin \{X_2, \dots, X_n\}\}}$ and $M_x = \sum_{y \in N_x} I_y$, so $\E[M_x] = s_{x, n}$. For distinct $y, z \in N_x$, we have $0 \le 1 - \mu(\{y\}) - \mu(\{z\}) \le (1 - \mu(\{y\}))(1 - \mu(\{z\}))$, so $\operatorname{Cov}(I_y, I_z) \le 0$ and $\operatorname{Var}(M_x) \le \sum_{y \in N_x} \operatorname{Var}(I_y) \le s_{x, n}$. If $s_{x,n}=0$ then $M_x=0$ almost surely. When $s_{x, n} > 0$, Cauchy--Schwarz on $M_x = M_x \ind_{\{M_x \ge 1\}}$ gives $s_{x, n}^2 \le \E[M_x^2]\Prob(M_x \ge 1) \le s_{x, n}(1 + s_{x, n})\Prob(M_x \ge 1)$, whence
\[
  \frac{1}{2}\min(1, s_{x, n})
  \le \frac{s_{x, n}}{1 + s_{x, n}}
  \le \Prob(M_x \ge 1)
  \le \min(1, s_{x, n}).
\]
When $N_x$ is infinite, $\{X_2, \dots, X_n\}$ contains at most $n - 1$ points so $\Prob(N_x \not\subseteq \{X_2, \dots, X_n\}) = 1$, while $\sum_{y \in N_x} \mu(\{y\}) \le 1$ forces $(1 - \mu(\{y\}))^{n - 1} \to 1$ along $N_x$ and thus $s_{x, n} = \infty$ and $\min(1, s_{x, n}) = 1$. Combining with $\Delta_K B_n \le D_n \le h(K) B_n$ proves~\eqref{eq:occ-pos}.

(4) On $\Z_{\ge 0}$ with $\mu(\{j\}) = 2^{-j - 1}$ and $n \ge 2$, every $y \in N_j$ satisfies $\mu(\{y\}) \ge 2^{-K}\mu(\{j\})$, while $j + 1 \in N_j$ has $\mu(\{j + 1\}) = \frac{1}{2}\mu(\{j\})$. At $j_* = \lceil \log_2 n \rceil$, we have $(4 n)^{-1} \le \mu(\{j_*\}) \le (2 n)^{-1}$ and $s_{j_*, n} \ge (1 - (4 n)^{-1})^{n - 1} \ge e^{-1/2} > 1/2$, so~\eqref{eq:occ-pos} gives $\E[D_n] \ge \frac{1}{4}\Delta_K \mu(\{j_*\}) \ge \Delta_K / (16 n)$. Conversely, $s_{j, n} \le 2 K \exp(-(n - 1) 2^{-K} 2^{-j - 1})$; splitting $\sum_{j \ge 0} 2^{-j - 1}\min(1, s_{j, n})$ at $j_0 = \lfloor \log_2 n \rfloor$ bounds the tail $j > j_0$ by $2^{-j_0 - 1} \le 1/n$ and the bulk $0 \le j \le j_0$ (putting $m = j_0 - j \ge 0$) by $(2 K / n)\sum_{m=0}^\infty 2^m \exp(-2^{-K-2} 2^m) = O(1/n)$.
\end{proof}

For example, at $K = 1$ on a countably infinite star with full support, Proposition~\ref{prop:occupancy}(1) and~\eqref{eq:first-shell} give $D_*(L, \lambda) = (L - \lambda)\mu(\{o\})$ at the hub $o$, whereas on any finite graph with full support $\Prob(D_n > 0) \le \sum_{x \in X} (1 - \mu(\{x\}))^n$. On infinite locally finite graphs, classical missing mass weights unobserved atoms by their own probabilities and already admits arbitrarily slow mean decay \cite[arXiv version, Proposition~4]{BerendKontorovich2012}. Metric missing mass measures the probability that a fresh draw lies outside the sample balls (see \cite[arXiv version, \S 4]{BerendKontorovich2012} and \cite[p.~3]{Maurer2022}). Here an arbitrarily rare unobserved neighbor can penalize a much heavier observed anchor, yielding eventual ratio divergence almost surely as well as in expectation even under super-exponential radial decay.

\begin{theorem}\label{thm:slow}
Let $(X, d)$ be an infinite, connected, locally finite undirected unit graph, fix a root vertex $o \in X$, and let $(a_n)_{n \ge 1}$ be any sequence of strictly positive real numbers satisfying $a_n \to 0$. There exists a single Borel probability measure $\mu$ on $X$ with full support $S = X$ and $\E[e^{t d(o, X_1)}] < \infty$ for every $t > 0$ such that, simultaneously for all $L > \lambda > 0$,
\begin{equation}\label{eq:slow-divergence}
  D_n(L, \lambda) \to 0,
  \quad
  \frac{D_n(L, \lambda)}{a_n} \to \infty \ \text{almost surely},
  \quad
  \frac{\E[D_n(L, \lambda)]}{a_n} \to \infty.
\end{equation}
\end{theorem}

\begin{proof}
We first extract an infinite sequence of pairwise vertex-disjoint edges $(x_j, y_j)$ ($j \ge 1$) in $X \setminus \{o\}$. Given $F_{m-1} = \{o, x_1, y_1, \dots, x_{m-1}, y_{m-1}\}$ ($m \ge 1$), local finiteness implies that the closed unit neighborhood $\ball(F_{m-1}, 1):=\bigcup_{v\in F_{m-1}}\ball(v,1)$ is finite; because $X$ is infinite and connected, any vertex $x_m \in X \setminus \ball(F_{m-1}, 1)$ has at least one neighbor $y_m \in X$, and $d(x_m, F_{m-1}) \ge 2$ ensures $y_m \notin F_{m-1}$.

For each $j \ge 1$, set $p_j = 2^{-j - 3}\exp(-d(o, x_j)^2) > 0$. Since $a_n \to 0$ and $\sum_{n \ge 1} e^{-n p_j^2 / 2} < \infty$, we may inductively choose strictly increasing integers $1 \le n_1 < n_2 < \dots$ such that for every $j \ge 1$,
\[
  \sup_{n \ge n_j} a_n \le \frac{p_j}{j},
  \qquad
  \sum_{n = n_j}^\infty \exp\Bigl(-\frac{n p_j^2}{2}\Bigr) \le 2^{-j}.
\]
Define $q_j = \min\{2^{-j} / n_{j + 1},\ 2^{-j - 3}\exp(-d(o, y_j)^2)\} > 0$, assign $\mu(\{x_j\}) = p_j$ and $\mu(\{y_j\}) = q_j$, enumerate any remaining vertices of $X \setminus (\{o\} \cup \bigcup_{j \ge 1}\{x_j, y_j\})$ as $(w_k)$ starting at $k=1$ and stopping if finite, with weights $\mu(\{w_k\}) = 2^{-k - 3}\exp(-d(o, w_k)^2) > 0$, and place the remaining mass $\mu(\{o\}) = 1 - \sum_{v \ne o} \mu(\{v\}) \ge 1 - 3\sum_{j=1}^\infty 2^{-j - 3} = 5/8 > 0$ at $o$. Then $S = X$, and for every $t > 0$, using $t r - r^2 \le t^2 / 4$,
\[
  \E\bigl[e^{t d(o, X_1)}\bigr]
  \le 1 + e^{t^2 / 4}\Bigl(3\sum_{j=1}^\infty 2^{-j - 3}\Bigr)
  = 1 + \frac{3}{8}e^{t^2 / 4} < \infty.
\]

By Theorems~\ref{thm:limit}(1) and~\ref{thm:graph}(3), $D_n(L,\lambda)\to 0$ on $\Omega_0$ for all $L>\lambda>0$. For each $j \ge 1$, Hoeffding's inequality gives $\Prob(\exists n \ge n_j : \mu_n(x_j) < p_j / 2) \le \sum_{n \ge n_j} e^{-n p_j^2 / 2} \le 2^{-j}$, and a union bound gives $\Prob(y_j \in A_{n_{j + 1}}) \le n_{j + 1} q_j \le 2^{-j}$. Since $\sum_{j=1}^\infty 2^{1 - j} < \infty$, Borel--Cantelli implies that almost surely, for all sufficiently large $j$ and every $n$ in the block $n_j \le n < n_{j + 1}$, we have $\mu_n(x_j) \ge p_j / 2$ and $y_j \notin A_n$, so $r(x_j) = 1 \le K$. By~\eqref{eq:graph-sandwich}, throughout $n_j \le n < n_{j + 1}$ we obtain $D_n(L, \lambda) \ge (L - \lambda) p_j / 2$ and hence $D_n(L, \lambda) / a_n \ge (L - \lambda) j / 2$. Because the blocks $[n_j, n_{j + 1})$ partition $\{n \ge n_1\}$, we conclude $D_n(L, \lambda) / a_n \to \infty$ almost surely, and Fatou's lemma yields $\E[D_n(L, \lambda)] / a_n \to \infty$.
\end{proof}

\section{Covering radii and multidimensional Gaussian sampling}\label{sec:gauss-multi}

The covering radius (fill distance) is $\rho_n=\sup_{y\in X} d(y,A_n)$. For a totally bounded space this is finite and continuous in the sample, since moving each candidate by at most $\delta$ changes all the distances to the sample by at most $\delta$. Compare the coverage criterion for Lipschitz optimization \cite[Proposition~3]{MalherbeVayatis2017} and compact ambiguity-set discretization \cite[Theorem~3.4]{LiuYuanZhang2021}. A hole near many anchors can affect even the average in~\eqref{eq:def-Dn}.

\begin{proposition}\label{prop:compact}
Let $(X, d)$ be a nonempty totally bounded metric space, $\mu$ a Borel probability measure on $X$ with full support $S = X$, and $L, \lambda > 0$ fixed. Then $D_n(L, \lambda) \le 3 L\rho_n + \lambda\rho_n^2$ holds deterministically, and there exist constants $c, C, c' > 0$ such that for all $n \ge 1$,
\begin{equation}\label{eq:compact-sandwich}
  \Prob\bigl\{D_n(L, \lambda) < c\rho_n\bigr\} \le C e^{-c' n}.
\end{equation}
In particular, if there exist $s > 0$, $t_0 > 0$, and $0 < c_1 \le c_2 < \infty$ such that $c_1 t^s \le \mu(B(y, t)) \le c_2 t^s$ for all $y \in X$ and $0 < t \le t_0$, then $\E[D_n(L, \lambda)] \asymp (\log n / n)^{1/s}$ as $n \to \infty$.
\end{proposition}

\begin{proof}
Because $(X, d)$ is totally bounded, it is separable and of finite diameter, and $\rho_n$ equals the supremum of $y \mapsto \min_{1 \le i \le n} d(y, X_i)$ over a countable dense set, hence is $\mathcal{F}$-measurable. Replacing any improving competitor $y \in B(X_i, R)$ by a nearest point $a \in A_n$ (so $d(y, a) \le \rho_n$) loses at most $L\rho_n + \lambda(2 R\rho_n + \rho_n^2) = 3 L\rho_n + \lambda\rho_n^2$, proving the deterministic upper bound.

For the lower bound, fix $y \in X$ and test $f_y(w) = -L d(w, y) \in \Lip_L(X)$. By the reverse triangle inequality, $d(x, z)^2 \ge (d(x, y) - d(z, y))^2 \ge d(x, y)^2 - 2 d(x, y) d(z, y)$ for all $x, z \in X$. Hence whenever $d(x, y) \le H/2 = L/(4\lambda)$ and $z \in X$,
\begin{equation}\label{eq:cone}
  \begin{aligned}
    P_{f_y}(x, y) - P_{f_y}(x, z)
    &= L d(z, y) + \lambda\bigl(d(x, z)^2 - d(x, y)^2\bigr) \\
    &\ge \bigl(L - 2\lambda d(x, y)\bigr) d(z, y)
    \ge \frac{L}{2}\,d(z, y).
  \end{aligned}
\end{equation}
Minimizing over $z \in A_n$ gives $Q f_y(x) - \max_{a \in A_n} P_{f_y}(x, a) \ge (L/2) d(y, A_n)$ for all $x \in B(y, H/2) \cap A_n$. Cover $X$ by finitely many open balls $B(w_1, H/4), \dots, B(w_m, H/4)$ and put $p_* = \min_{1 \le j \le m} \mu(B(w_j, H/4)) > 0$. Every $B(y, H/2)$ contains at least one $B(w_j, H/4)$. On the event $\bigcap_{j=1}^m \{\mu_n(B(w_j, H/4)) \ge p_* / 2\}$, whose complement has probability at most $m e^{-n p_*^2 / 2}$ by Hoeffding's inequality, we obtain $D_n(L, \lambda) \ge \sup_{y \in X} \mu_n g_{A_n, f_y} \ge (L p_* / 4)\rho_n$, establishing~\eqref{eq:compact-sandwich}.

Under the $s$-regularity hypothesis, $\E[\rho_n] \asymp (\log n / n)^{1/s}$ follows as in Reznikov and Saff \cite[Corollary~2.3]{ReznikovSaff2016}. Explicitly, for $0 < t \le t_0 / 2$, a maximal set $Z_t \subseteq X$ with pairwise distances at least $2t$ has disjoint $t$-balls and covering $2 t$-balls, so $(2^s c_2)^{-1} t^{-s} \le \abs{Z_t} \le c_1^{-1} t^{-s}$. Taking $t_n = ((2 + 1/s)/c_1)^{1/s}(\log n / n)^{1/s}$, if $A_n$ meets $B(z, t_n)$ for every $z \in Z_{t_n}$ then $\rho_n \le 3 t_n$ and $3 L\rho_n + \lambda\rho_n^2 = O(t_n)$, while the union failure probability is at most $\abs{Z_{t_n}}(1 - c_1 t_n^s)^n = O(n^{-1 - 1/s}/\log n) = o(t_n)$ (and $D_n \le M$ everywhere), giving $\E[D_n] = O(t_n)$. Conversely, taking $t_n' = a(\log n / n)^{1/s}$ with $c_2 a^s \le 1/4$, each disjoint ball $B(z, t_n')$ ($z \in Z_{t_n'}$) has empty probability at least $n^{-1/2}$ for large $n$; nonpositive covariance of disjoint empty indicators bounds the variance of the empty count $N_{\mathrm{emp}}$ by $\E[N_{\mathrm{emp}}] \gtrsim n^{1/2}/\log n \to \infty$, so $\Prob(\rho_n \ge t_n') \ge \Prob(N_{\mathrm{emp}} \ge 1) \to 1$. Combining with~\eqref{eq:compact-sandwich} gives $\E[D_n] \gtrsim t_n'$.
\end{proof}

We now state our Euclidean Gaussian rate theorem across all dimensions and prove the multidimensional case $d \ge 2$; Section~\ref{sec:gauss-line} establishes the one-dimensional rate.

\begin{theorem}\label{thm:gauss}
Let $\mu = \mathcal{N}(0, I_d)$ be the standard Gaussian measure on $\R^d$ ($d \ge 1$) with Euclidean distance, and fix $L, \lambda > 0$ with $H = L/(2\lambda)$. As $n \to \infty$,
\begin{equation}\label{eq:gauss-rates}
  \E\bigl[D_n(L, \lambda)\bigr] \asymp
  \begin{cases}
    n^{-1}\exp\bigl(H\sqrt{2\log n}\bigr), & d = 1, \\
    (\log n / n)^{1/d}, & d \ge 2,
  \end{cases}
\end{equation}
where the implicit positive constants depend only on $d$, $L$, and $\lambda$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:gauss} for $d \ge 2$]
Write $\phi_d(w) = (2\pi)^{-d/2} e^{-\norm{w}^2 / 2}$. For the lower bound, pack at least $c_1 t_n^{-d}$ pairwise disjoint open balls $B(z_j, t_n) \subseteq B(0, H/4)$ on a cubic grid of radius $t_n = c_0(\log n / n)^{1/d}$, choosing $c_0 > 0$ small enough that $\mu(B(z_j, t_n)) \le (\log n)/(4 n)$. For large $n$, each ball is missed by $A_n$ with probability at least $n^{-1/2}$. By nonpositive covariance of disjoint empty indicators, the empty count has variance at most its mean $\gtrsim n^{1/2}/\log n \to \infty$, so with probability tending to one some ball $B(z_{j_*}, t_n)$ is empty and $\mu_n(B(0, H/4)) \ge \frac{1}{2}\mu(B(0, H/4))$. Every anchor $X_i \in B(0, H/4)$ satisfies $\norm{X_i - z_{j_*}} < H/2$, so applying~\eqref{eq:cone} with $f(w) = -L\norm{w - z_{j_*}}$ gives $D_n(L, \lambda) \ge \frac{L}{4}\mu(B(0, H/4)) t_n$ with probability tending to one, proving $\E[D_n(L, \lambda)] \gtrsim (\log n / n)^{1/d}$.

For the upper bound, the single-anchor supremum is measurable by the same lower semicontinuity argument as in Lemma~\ref{lem:modulus}(2). Bounding each summand separately and using exchangeability gives
\[
  \E[D_n] \le \E\Bigl[\sup_{f \in \Lip_L(\R^d)} g_{A_n, f}(X_1)\Bigr].
\]
Fix $n \ge 3$, condition on $X_1 = x \in \R^d$, and set
\[
  t_x = A\Bigl(\frac{\log n}{n}\Bigr)^{1/d} \exp\Bigl(\frac{(\norm{x} + R + 1)^2}{2 d}\Bigr),
\]
with $A = A(d, L, \lambda) > 0$ chosen below. If $t_x > 1$, then $\sup_f g_{A_n, f}(x) \le M < M t_x$ deterministically. Suppose $t_x \le 1$, and let $W_x \subseteq \ball(x, R)$ be a maximal $(t_x / 2)$-separated subset. Volume comparison of disjoint $(t_x / 4)$-balls inside $B(x, R + 1)$ gives $\abs{W_x} \le (4(R + 1))^d t_x^{-d} \le C_1 n$. Every point of $B(w, t_x / 2)$ ($w \in W_x$) has norm at most $\norm{x} + R + 1/2 < \norm{x} + R + 1$, so
\[
  \mu\bigl(B(w, t_x / 2)\bigr)
  \ge c_2 t_x^d \exp\Bigl(-\frac{(\norm{x} + R + 1)^2}{2}\Bigr)
  = c_2 A^d\,\frac{\log n}{n}.
\]
Fix $A$ with $c_2 A^d = 6$. Since $n \ge 3$ implies $n - 1 \ge 2 n / 3$, the probability that $\{X_2, \dots, X_n\}$ misses a given $B(w, t_x / 2)$ is at most $n^{-4}$, and a union bound over $W_x$ gives failure probability at most $C_1 n^{-3} \le C_1 A^{-1} t_x$. When every $B(w, t_x / 2)$ is hit, every $y \in \ball(x, R)$ lies within distance $t_x \le 1$ of $A_n$, so candidate replacement costs at most $(3 L + \lambda) t_x$ uniformly over $f \in \Lip_L(\R^d)$. Hence $\E[\sup_f g_{A_n, f}(X_1) \mid X_1 = x] \le C_2 t_x$ for all $x \in \R^d$. Finally, because $d \ge 2$, we have $(2 d)^{-1} - 2^{-1} = -(d - 1)/(2 d) \le -1/4 < 0$, so
\[
  \frac{(\norm{x} + R + 1)^2}{2 d} - \frac{\norm{x}^2}{2}
  = -\frac{d - 1}{2 d}\norm{x}^2 + \frac{R + 1}{d}\norm{x} + \frac{(R + 1)^2}{2 d}
\]
 makes $\exp((\norm{x} + R + 1)^2 / (2 d))$ integrable against $\phi_d(x)$ on $\R^d$, yielding $\E[D_n(L, \lambda)] \le C_3 (\log n / n)^{1/d}$.
\end{proof}

\section{The one-dimensional Gaussian rate}\label{sec:gauss-line}

Write $\phi(w) = (2\pi)^{-1/2} e^{-w^2 / 2}$ for the standard normal density on $\R$. Since $u \mapsto u / \phi(u)$ increases continuously from $0$ to $\infty$ on $[0, \infty)$, for each $n \ge 1$ there is a unique $b = b_n > 0$ satisfying $n\phi(b) = b$. Taking logarithms gives $b^2 = 2\log n - 2\log b - \log(2\pi)$, whence $\abs{b - \sqrt{2\log n}} = O((\log\log n)/\sqrt{\log n}) = o(1)$ and $e^{H b} = (1 + o(1))\exp(H\sqrt{2\log n})$. It therefore suffices to establish $\E[D_n(L, \lambda)] \asymp e^{H b} / n$ for large $n$.

\subsection{Upper bound via one-sided inward spacings}\label{subsec:gauss-upper}

Fix $x \in \R$ and $f \in \Lip_L(\R)$. By continuity and quadratic decay of $P_f(x, y)$ as $\abs{y - x} \to \infty$, $P_f(x, \cdot)$ attains its global maximum at some $y \in \R$. Moreover, $r := \abs{y - x} \le H$: if $r > H$, moving to $y_H = x + H\operatorname{sgn}(y - x)$ would satisfy $P_f(x, y) - P_f(x, y_H) \le L(r - H) - \lambda(r^2 - H^2) = -\lambda(r - H)^2 < 0$ (using $L = 2\lambda H$). For any sampled point $z$ on the closed segment between $x$ and $y$, putting $g = \abs{y - z} \in [0, r]$ gives $\abs{x - z} = r - g$ and therefore
\begin{equation}\label{eq:one-sided}
  P_f(x, y) - P_f(x, z)
  \le L g - \lambda r^2 + \lambda(r - g)^2
  = 2\lambda(H - r)g + \lambda g^2.
\end{equation}
Near the outer endpoint $r \approx H$, the factor $H - r$ dampens the linear spacing cost precisely where $\phi$ is smallest.

\begin{lemma}\label{lem:spacing}
Fix $n \ge 2$ and a deterministic anchor $x \in \R$. Let $I \subseteq [x, \infty)$ (or $I \subseteq (-\infty, x]$) be a fixed closed interval of length $\ell \ge 0$, and suppose $\phi(w) \ge m / n > 0$ for every $w$ on the closed segment between $x$ and any $y \in I$. For independent draws $X_2, \dots, X_n \sim \mathcal{N}(0, 1)$, let $G$ denote the supremum over $y \in I$ of the distance from $y$ to the nearest element of $\{x, X_2, \dots, X_n\}$ lying on the closed segment between $x$ and $y$. Then for $p \in \{1, 2\}$, with an absolute constant $C_p > 0$,
\begin{equation}\label{eq:spacing-moment}
  \E[G^p] \le C_p\Bigl(\frac{\log(e + m\ell)}{m}\Bigr)^p.
\end{equation}
\end{lemma}

\begin{proof}
By reflection assume $I = [a, a + \ell] \subseteq [x, \infty)$; if $\ell = 0$ and $a = x$, then $G = 0$. The last sampled point in $[x,y]$ is constant for a short interval to the right of $y$, since the sample is finite. Thus right-continuity of $y \mapsto y - \max(\{x\} \cup (\{X_2, \dots, X_n\} \cap [x, y]))$ reduces the supremum to $(I \cap \mathbb{Q}) \cup \{a, a + \ell\}$, by approximation from the right, so $G$ is measurable. Fix $t > 0$ and suppose $G > t$. Then some $y \in I$ satisfies $y - x > t$ and $(y - t, y] \cap \{X_2, \dots, X_n\} = \varnothing$. Consider the deterministic mesh of closed cells $Q_k = [a - t + k(t/4), a - t + (k + 1)(t/4)]$ for $0 \le k \le K_t := \lfloor 4 + 4\ell / t \rfloor$. Because $y - t \in [a - t, a + \ell - t]$, the interval $(y - t, y]$ of length $t$ contains at least one cell $Q_{k_*}$, which automatically lies in $[x, y] \subseteq [x, a + \ell]$ where $\phi \ge m / n$. Count only cells contained in $[x,a+\ell]$. There are at most $K_t + 1 \le 5(1 + \ell / t)$ such cells, each of Gaussian mass at least $m t / (4 n)$. Since $n \ge 2$ implies $n - 1 \ge n / 2$, the $n - 1$ draws $X_2, \dots, X_n$ miss each valid cell with probability at most $(1 - m t / (4 n))^{n - 1} \le e^{-m t / 8}$. For $u = m t \ge 1$, a union bound gives
\[
  \Prob(m G > u)
  \le \min\Bigl\{1,\ 5\Bigl(1 + \frac{m\ell}{u}\Bigr)e^{-u / 8}\Bigr\}
  \le \min\bigl\{1,\ 5(1 + m\ell)e^{-u / 8}\bigr\}.
\]
Integrating $p u^{p - 1}\Prob(m G > u)$ on $[0, \infty)$ by splitting at $u_0 = 8\log(e + m\ell) \ge 8$ bounds $\E[(m G)^p]$ by $u_0^p + 5 p \int_0^\infty (u_0 + v)^{p - 1} e^{-v / 8} \dd v \le C_p u_0^p / 8^p$, proving~\eqref{eq:spacing-moment}.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:gauss} for $d = 1$]
By exchangeability and symmetry of $\phi$,
\[
  \E[D_n] \le 2\int_0^\infty
    \E\Bigl[\sup_{f \in \Lip_L(\R)} g_{\{x, X_2, \dots, X_n\}, f}(x)\Bigr]\phi(x) \dd x.
\]
Assume $n$ is large enough that $b \ge \max(4 H + 4, 8)$. For $x \ge 0$, set $u = x + H \ge H$ and $m = n\phi(u)$, noting the exact density identity
\begin{equation}\label{eq:phi-ratio}
  \frac{\phi(x)}{m}
  = \frac{\phi(u - H)}{n\phi(u)}
  = \frac{1}{n}\exp\Bigl(H u - \frac{H^2}{2}\Bigr).
\end{equation}
We split $x \ge 0$ into three regimes according to $u$, estimating the integral before the factor $2$.
\begin{enumerate}
  \item \emph{Outer tail $u > b$ ($x > b - H \ge b / 2$).} Using $g_{\{x, X_2, \dots, X_n\}, f}(x) \le M$, $\int_v^\infty \phi \le \phi(v) / v$ at $v = b - H$, and~\eqref{eq:phi-ratio} at $u = b$ ($m = b$) bounds this contribution by $M\phi(b - H)/(b - H) \le 2 M e^{-H^2 / 2} e^{H b} / n$.

  \item \emph{Bulk $H \le u \le b / 2$.} Every $w \in [x - H, x + H]$ satisfies $\abs{w} \le x + H = u$, so $\phi(w) \ge m / n$. Applying Lemma~\ref{lem:spacing} ($p = 1$) to $[x, x + H]$ and $[x - H, x]$ ($\ell = H$) and using $g \le H$ in~\eqref{eq:one-sided} bounds the conditional mean gap by $C(\log n) / m$. Integrating via~\eqref{eq:phi-ratio} gives at most $C' n^{-1}(\log n) e^{H b / 2} = o(e^{H b} / n)$.

  \item \emph{Intermediate zone $b / 2 < u \le b$.} Cover $[x, x + H]$ and $[x - H, x]$ by closed shells $I_{j, \pm} = \{y : \pm(y - x) \in [0, H],\ j / b \le H - \abs{y - x} \le (j + 1)/b\}$ for $0 \le j \le \lfloor b H \rfloor$, each of length $\ell_j \le 1 / b$. Because $x \ge 0$ and $j / b \le H$, every point $w$ on the segment between $x$ and any $y \in I_{j, +} \cup I_{j, -}$ satisfies $-(u - j / b) \le x - H + j / b \le w \le x + H - j / b = u - j / b$, so $\abs{w} \le u - j / b$. Using $u \ge b / 2$, $j / b \le H$, and $b \ge 2 H$, we obtain
  \[
    n\phi(w)
    \ge n\phi\Bigl(u - \frac{j}{b}\Bigr)
    = m\exp\Bigl(\frac{u j}{b} - \frac{j^2}{2 b^2}\Bigr)
    \ge m e^{j / 4}.
  \]
  Write $A = \log(e + m / b) \ge 1$. Applying Lemma~\ref{lem:spacing} on each shell $I_{j, \pm}$ with density parameter $m_j = m e^{j / 4}$ and $\log(e + m_j \ell_j) \le A + j$, and summing~\eqref{eq:one-sided} over $0 \le j \le \lfloor b H \rfloor$, bounds the conditional mean of $\sup_{f \in \Lip_L(\R)} g_{\{x, X_2, \dots, X_n\}, f}(x)$ by
  \[
    C\sum_{j=0}^{\lfloor b H \rfloor}
      \left(\frac{(j + 1)(A + j) e^{-j / 4}}{b m}
            + \frac{(A + j)^2 e^{-j / 2}}{m^2}\right)
    \le C'\,\frac{A}{b m},
  \]
  where the second series is absorbed into the first because $u \le b$ implies $m / b = \exp((b^2 - u^2)/2) \ge 1$, so $(A / m) / (1 / b) = \log(e + m/b) / (m/b) \le \log(e + 1)$. Moreover, $(b^2 - u^2)/2 \le b(b - u)$ implies $A \le \log(e + 1) + b(b - u)$, so $A / b \le 1 + (b - u)$. Putting $t = b - u \in [0, b / 2)$ and integrating against $\phi(x)$ via~\eqref{eq:phi-ratio} yields at most
  \[
    \frac{C' e^{-H^2 / 2} e^{H b}}{n}\int_0^\infty (1 + t) e^{-H t} \dd t
    = O\Bigl(\frac{e^{H b}}{n}\Bigr),
  \]
\end{enumerate}
completing the upper bound for $d = 1$.
\end{proof}

\newpage
\subsection{Lower bound using one score for many holes}\label{subsec:gauss-lower}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:gauss} for $d = 1$]
Take $n$ sufficiently large that $b \ge \max(16, 16\lambda / L, H + 4)$. Define $N_b = \lfloor (b - 1)/8 \rfloor \ge b / 16 - 1$ and closed intervals
\[
  I_j = \Bigl[u_j,\ u_j + \frac{1}{b}\Bigr] \subseteq [b - 2, b - 1],
  \qquad
  u_j = b - 2 + \frac{8 j}{b}
  \quad (0 \le j \le N_b).
\]
Distinct intervals $I_j, I_k$ ($j \ne k$) are separated by at least $7 / b$. Put $m_j = n\phi(u_j)$, noting $m_j \ge n\phi(b - 1) = b e^{b - 1/2}$, and set $t_j = c b / m_j$ with $c = 1/8$. Since $(1 / b) / (2 t_j) = m_j / (2 c b^2) \ge 4 e^{b - 1/2} / b \to \infty$, each $I_j$ contains at least $m_j / (4 c b^2)$ pairwise disjoint subintervals of length $2 t_j$. Each subinterval has Gaussian mass at most $2 t_j \phi(u_j) = 2 c b / n$, hence is missed by $A_n$ with probability at least $e^{-4 c b} = e^{-b / 2}$ for large $n$. By nonpositive covariance of disjoint empty indicators, the probability that $I_j$ contains no empty subinterval is at most the reciprocal of the expected empty count, namely at most $4 c b e^{-(b - 1)/2}$. A union bound over $0 \le j \le N_b$ shows that with probability $1 - O(b^2 e^{-b / 2}) \to 1$, every $I_j$ contains a midpoint $y_j \in I_j$ satisfying $d(y_j, A_n) \ge t_j$.

Next set $J_j = I_j - H + 2 / b$ ($0 \le j \le N_b$), which are pairwise disjoint intervals of width $1 / b$. For every $w \in J_j$, writing $w = (u_j - H) + \theta$ with $\theta \in [2 / b, 3 / b]$ and $0 \le u_j - H \le b$ gives $(u_j - H)^2 - w^2 = -2(u_j - H)\theta - \theta^2 \ge -7$, so $\phi(w) \ge e^{-7}\phi(u_j - H)$ and $\mu(J_j) \ge (e^{-7} / b)\phi(u_j - H)$. Using~\eqref{eq:phi-ratio}, $n\mu(J_j) \ge (e^{-7} / b) m_j e^{H u_j - H^2 / 2} \ge c_1 e^{(1 + H)b}$. By Chebyshev's inequality on the binomial counts $n\mu_n(J_j)$ and a union bound over $0 \le j \le N_b$, the event $\bigcap_{j=0}^{N_b} \{\mu_n(J_j) \ge \frac{1}{2}\mu(J_j)\}$ has probability $1 - O(b e^{-(1 + H)b}) \to 1$.

Intersect these two high-probability events (without assuming independence between them), put $Y = \{y_0, \dots, y_{N_b}\}$, and define the single common score
\begin{equation}\label{eq:multi-peak}
  f(z) = \Bigl(L - \frac{4\lambda}{b}\Bigr) z - \frac{4\lambda}{b}\,d(z, Y).
\end{equation}
Because $b \ge 4\lambda / L$, we have $\abs{L - 4\lambda / b} + 4\lambda / b = L$, so $f \in \Lip_L(\R)$. For $b>8\lambda/L$ the score itself is strictly increasing, since the distance term costs at most $4\lambda/b$ per unit displacement. The peaks below belong to the penalized payoffs. Fix $0 \le j \le N_b$, an anchor $x \in J_j$, and any competitor $z \in \R$. The linear-plus-quadratic part $(L - 4\lambda / b) z - \lambda(z - x)^2$ has vertex $v = x + H - 2 / b \in I_j$, so $\abs{v - y_j} \le 1 / b$. Putting $w = \abs{z - y_j}$ and using $d(y_j, Y) = 0$ gives
\begin{align*}
  \lambda^{-1}\bigl(P_f(x, y_j) - P_f(x, z)\bigr)
  &= (z - y_j)^2 - 2(v - y_j)(z - y_j) + \frac{4}{b}\,d(z, Y) \\
  &\ge w^2 - \frac{2 w}{b} + \frac{4}{b}\,d(z, Y)
  \ge \frac{w}{b}:
\end{align*}
indeed, if $w \le 3 / b$, the $7 / b$ separation between intervals ensures $d(z, Y) = w$, giving $w^2 + 2 w / b \ge w / b$; if $w \ge 3 / b$, then $w(w - 2 / b) \ge w / b$ directly. Testing every $z = a \in A_n$ (so $w \ge d(y_j, A_n) \ge t_j$) shows that every anchor $x \in J_j \cap A_n$ incurs gap at least $\lambda t_j / b = \lambda c / m_j$. Summing over the disjoint intervals $J_j$ via~\eqref{eq:phi-ratio} and noting $u_j \ge b - 2$ for all $0 \le j \le N_b$ yields
\[
  D_n(L, \lambda)
  \ge \sum_{j=0}^{N_b} \frac{\mu(J_j)}{2}\,\frac{\lambda c}{m_j}
  \ge \frac{\lambda c e^{-7} e^{-H^2 / 2}}{2 b n}\sum_{j=0}^{N_b} e^{H u_j}
  \ge c_2\,\frac{e^{H b}}{n}
\]
with probability tending to one, establishing $\E[D_n(L, \lambda)] \gtrsim e^{H b} / n$.
\end{proof}

\begin{remark}\label{rem:moving-mass}
Deheuvels~\cite{Deheuvels1985} studies the limiting behavior of the largest spacing between successive Gaussian order statistics in the observed range. In~\eqref{eq:def-Dn}, anchors near $b-H$ can look outward by $H$ to regions of density $\phi(x+H)=e^{-Hx-H^2/2}\phi(x)$. Averaging the penalized gaps for a shared score produces the factor $\exp(H\sqrt{2\log n})$ over $1/n$ on the line.

This fixed-scale average also differs from the moving-minimum ball mass
\[
  \underline{p}(\varepsilon) = \inf_{\norm{z} \le R_\varepsilon} \mu\bigl(\ball(z, r_\varepsilon)\bigr)
\]
with $r_\varepsilon\asymp\sqrt{\varepsilon}$ and $R_\varepsilon\asymp1/\sqrt{\varepsilon}$ in \cite[Appendix~D.2, Remark~D.2]{Abdollahpoorrostam2026}. Google DeepMind~\cite{GoogleDeepMind2026MPA} previously identified and formalized the failure of the proposed Gaussian lower bound $\Omega(\varepsilon^{d/2})$ for these radii. In dimension one, $R_\varepsilon>r_\varepsilon$ eventually, so the interval centered at $R_\varepsilon$ gives
\[
 \underline{p}(\varepsilon)\le 2r_\varepsilon\phi(R_\varepsilon-r_\varepsilon)
 =O(\sqrt{\varepsilon}\,e^{-c/\varepsilon})
\]
for some $c>0$. In every dimension $d\ge1$, a maximal set of centers in $\ball(0,R_\varepsilon)$ at pairwise distances strictly greater than $2r_\varepsilon$ has disjoint closed $r_\varepsilon$-balls. Its closed $2r_\varepsilon$-balls cover $\ball(0,R_\varepsilon)$, so volume comparison gives at least $(R_\varepsilon/(2r_\varepsilon))^d$ centers. The smallest ball mass is therefore at most $(2r_\varepsilon/R_\varepsilon)^d=O(\varepsilon^d)$. This upper bound cannot guarantee coverage. Theorem~\ref{thm:gauss} gives fixed-scale expectation orders only, without exact constants, almost-sure two-sided bounds or a lower bound for particle-ascent error.
\end{remark}

\section{Presentation move graphs and point-mass transport}\label{sec:ac}

Theorem~\ref{thm:graph} shows that above the threshold $L = \lambda$, uniform sample approximation on a connected countable unit graph depends on local finiteness, which can change when one generating set of elementary moves is replaced by another with the same reachability relation.

Fix an integer $k \ge 2$ and the free group $F_k$ on a marked ordered alphabet $(x_1, \dots, x_k)$. Let $\mathcal{P}_k$ denote the countable set of ordered $k$-tuples $P = (w_1, \dots, w_k)$ of freely reduced words in $\{x_1^{\pm 1}, \dots, x_k^{\pm 1}\}^*$; no quotient by cyclic permutation, row permutation, or basis change is taken. Define two simple undirected unit-edge graphs $\Gamma_k^{\mathrm{word}}$ and $\Gamma_k^{\mathrm{let}}$ on $\mathcal{P}_k$ (omitting self-loops and collapsing parallel edges):
\begin{itemize}
  \item In both graphs, inverting one row $w_i \mapsto w_i^{-1}$ ($1 \le i \le k$) or right-multiplying one row by another or its inverse $w_i \mapsto \red(w_i w_j^{\pm 1})$ ($1 \le i \ne j \le k$, freely reduced) has unit cost~$1$.
  \item In $\Gamma_k^{\mathrm{word}}$, conjugating one row $w_i \mapsto \red(g w_i g^{-1})$ ($1 \le i \le k$) by an \emph{arbitrary} word $g \in F_k$ has unit cost~$1$ \cite[arXiv version, pp.~2--3]{Miasnikov1999}.
  \item In $\Gamma_k^{\mathrm{let}}$, a unit-cost conjugation $w_i \mapsto \red(u w_i u^{-1})$ ($1 \le i \le k$) is restricted to a \emph{single generator letter or inverse} $u \in \{x_1^{\pm 1}, \dots, x_k^{\pm 1}\}$ (compare \cite[arXiv version, pp.~2--3]{Miasnikov1999} and the generator-move convention of~\cite{SAIR2026}).
\end{itemize}
More generally, set $\mathcal{P}_{\ge k} = \bigcup_{m = k}^\infty \mathcal{P}_m$ on nested ordered alphabets $(x_1, \dots, x_m)$, and form the canonically stabilized graphs $\Gamma_{\ge k}^{\mathrm{word}}$ and $\Gamma_{\ge k}^{\mathrm{let}}$ by adjoining the reversible unit edge $(w_1, \dots, w_m) \leftrightarrow (w_1, \dots, w_m, x_{m + 1})$ whenever $x_{m + 1}^{\pm 1}$ does not appear in $w_1, \dots, w_m$. Write $E_k = (x_1, \dots, x_k)$.

\begin{proposition}\label{prop:ac-graphs}
Fix $k \ge 2$.
\begin{enumerate}
  \item $\Gamma_k^{\mathrm{word}}$ and $\Gamma_k^{\mathrm{let}}$ have identical connected components on $\mathcal{P}_k$, and $\Gamma_{\ge k}^{\mathrm{word}}$ and $\Gamma_{\ge k}^{\mathrm{let}}$ have identical connected components on $\mathcal{P}_{\ge k}$. Let $\mathcal{C}_k$ and $\mathcal{C}_{\ge k}$ denote the common connected components of $E_k$, both of which are countably infinite and admit full-support probability measures.
  \item Every vertex of $\Gamma_k^{\mathrm{let}}$ has degree at most $4 k^2 - k$, and every rank-$m$ vertex of $\Gamma_{\ge k}^{\mathrm{let}}$ has degree at most $4 m^2 - m + 2$, so both $\Gamma_k^{\mathrm{let}}|_{\mathcal{C}_k}$ and $\Gamma_{\ge k}^{\mathrm{let}}|_{\mathcal{C}_{\ge k}}$ are locally finite. By contrast, $E_k$ has infinitely many distinct neighbors $(x_2^j x_1 x_2^{-j}, x_2, \dots, x_k)$ ($j \ge 1$) in both $\Gamma_k^{\mathrm{word}}|_{\mathcal{C}_k}$ and $\Gamma_{\ge k}^{\mathrm{word}}|_{\mathcal{C}_{\ge k}}$.
  \item Consequently, for every full-support Borel probability measure $\mu$ on $\mathcal{C}_k$ (respectively $\mathcal{C}_{\ge k}$) and every $L > \lambda > 0$, one has $D_n(L, \lambda) \to 0$ almost surely in the letter-conjugation metric (with no law-independent rate by Theorem~\ref{thm:slow}), whereas $D_n(L, \lambda) \to D_*(L, \lambda) \ge (L - \lambda)\mu(\{E_k\}) > 0$ almost surely in the word-conjugation metric.
\end{enumerate}
\end{proposition}

\begin{proof}
Every reduced word $g = u_1 \cdots u_r$ ($u_s \in \{x_1^{\pm 1}, \dots, x_m^{\pm 1}\}$) factors $w_i \mapsto \red(g w_i g^{-1})$ into $r$ single-letter conjugations applied from $u_r$ to $u_1$, proving~(1); countability of $\mathcal{C}_k$ and $\mathcal{C}_{\ge k}$ allows normalizing any strictly positive summable weights. At rank $m$, there are $m$ inversions, $2 m(m - 1)$ signed right multiplications, $2 m^2$ single-letter conjugations, at most one isolated birth to rank $m + 1$, and at most one isolated deletion to rank $m - 1$, giving the degree bounds in~(2), while the freely reduced words $x_2^j x_1 x_2^{-j}$ ($j \ge 1$) have distinct lengths $2 j + 1$ since $k \ge 2$. Part~(3) follows from Theorem~\ref{thm:graph}(3) and Theorem~\ref{thm:slow}; explicitly, in the word metric, for any nonempty finite $A \subseteq \mathcal{C}_k$ (or $\mathcal{C}_{\ge k}$), choosing a neighbor $y \notin A$ of $E_k$ and testing $f(w) = L\ind_{\{w = y\}} \in \Lip_L$ gives $g_{A, f}(E_k) \ge L - \lambda$ and hence $D_*(L, \lambda) \ge (L - \lambda)\mu(\{E_k\}) > 0$.
\end{proof}

We close this section by recording a separate small-budget optimal-transport calculation around a single input presentation, showing that first-order Wasserstein perturbation is blind to positive discrete graph distance.

\newpage
\begin{proposition}\label{prop:dirac-budget}
Let $(X, d)$ be a metric space, $T \subseteq X$ a Borel terminal set, $x \in X$, and $p \ge 1$. For $\varepsilon \ge 0$, define over Borel probability measures $\nu$ on $X$ the supremum
\[
  V_p(x, T; \varepsilon)
  = \sup\Bigl\{\nu(T) : \int_X d(x, y)^p \dd\nu(y) \le \varepsilon^p\Bigr\}.
\]
Then $V_p(x, \varnothing; \varepsilon) = 0$ and $V_p(x, T; \varepsilon) = 1$ if $x \in T$. If $T \ne \varnothing$, $x \notin T$, and $a := d(x, T) > 0$ is attained at some $y_* \in T$ (which holds for every nonempty $T$ whenever $d$ takes integer values), then the supremum is attained for all $\varepsilon \ge 0$ and equals
\begin{equation}\label{eq:dirac-split}
  V_p(x, T; \varepsilon) = \min\bigl\{1,\ (\varepsilon / a)^p\bigr\}.
\end{equation}
Under the hypotheses of~\eqref{eq:dirac-split}, for $p>1$, the right derivative $\left.\frac{\mathrm{d}^+}{\mathrm{d}\varepsilon}\right|_{\varepsilon = 0} V_p(x, T; \varepsilon)$ vanishes.
\end{proposition}

\begin{proof}
The cost integral equals $W_p(\delta_x,\nu)^p$ because the first coordinate of any coupling is almost surely $x$. The cases $T = \varnothing$ and $x \in T$ (via $\nu = \delta_x$) are immediate. When $x \notin T$ and $d(x, y_*) = a > 0$ with $y_* \in T$, any feasible $\nu$ satisfies $\varepsilon^p \ge \int_T d(x, y)^p \dd\nu(y) \ge a^p \nu(T)$ and $\nu(T) \le 1$, so $\nu(T) \le \min\{1, (\varepsilon / a)^p\}$. Conversely, setting $q = \min\{1, (\varepsilon / a)^p\} \in [0, 1]$ and $\nu_* = (1 - q)\delta_x + q\delta_{y_*}$ gives $\int_X d(x, y)^p \dd\nu_*(y) = q a^p \le \varepsilon^p$ and $\nu_*(T) = q$, proving~\eqref{eq:dirac-split}. When $p > 1$, $(\varepsilon / a)^p / \varepsilon = \varepsilon^{p - 1} / a^p \to 0$ as $\varepsilon \downarrow 0$.
\end{proof}

The positive-distance qualification matters. On $\R$, take $x=0$ and $T=(0,1)$. At zero budget only $\delta_0$ is feasible. For each $\varepsilon>0$ a point mass at $\min(\varepsilon,1/2)$ is feasible and gives value one.

The two-point optimizer in~\eqref{eq:dirac-split} illustrates the mass splitting discussed in \cite[arXiv version, \S 2.4, Remark~6]{BlanchetMurthy2019}. The joint first-order transport expansion of \cite[Theorem~3.6 and Appendix~C.3.1]{Schneider2026} assumes bounded losses with local differentiability at interior sample trajectories. Even on $(x_1 x_2, x_2) \in \mathcal{C}_2$, which lies at distance $a = 1$ from $T = \{(x_1, x_2)\}$ by a single signed right multiplication, the right derivative at $\varepsilon = 0$ vanishes for every $p > 1$, and the order-$p$ coefficient $a^{-p}$ merely re-encodes the unknown distance $a$.

\section{Verification and reproducibility}\label{sec:checks}

\subsection{Deterministic finite sanity controls}\label{subsec:controls}

All theorems in Sections~\ref{sec:limit}--\ref{sec:ac} are established by self-contained mathematical proofs and do not rely on finite enumeration. As an independent check against sign, constant, or quantifier errors, a deterministic standard-library Python~3.12.3 script retained in the project records (and not distributed with this paper) executes the following exact rational and integer checks with core dumps and bytecode generation disabled:
\begin{enumerate}
  \item \emph{Graphs and quantifiers.} On the $44$ connected labeled simple graphs with one to four vertices, the script tests every nonempty sampled set for $(1,2)$ and $(L,1)$, $1\le L\le 6$ integral. Across $4{,}214$ cases and $8{,}883$ sampled anchors it checks the common lower witness in~\eqref{eq:graph-sandwich} and compares the single-anchor optimum~\eqref{eq:single-anchor} to the shell bounds. That optimum strictly exceeds the lower value $762$ times and falls strictly below the upper value $2{,}322$ times. It also checks~\eqref{eq:first-shell} and makes $12{,}326$ normalized integer-score tests through three vertices. On the four-vertex path a grid of $97$ McShane extensions gives maxima $7/2$ and $11/3$ for the two batches in Remark~\ref{rem:graph-sharpness}(3). Finite star tests use up to $40$ leaves and four ball radii.
  \item \emph{Occupancy and moving scales.} On the three-vertex path, two laws (one missing an endpoint), $1\le n\le5$ and $K\in\{1,2\}$ give $1{,}452$ ordered sample cases including zero weights. The code compares $\E[B_n]$ with~\eqref{eq:occ} and the positive occupancy estimates used for~\eqref{eq:occ-pos}. It checks the expectation identity in Remark~\ref{rem:ui-and-scale}(2) at $12$ sample sizes.
  \item \emph{Gaussian quadratic-cone and inward-spacing identities.} Checks $4{,}356$ rational grid triples for the payoff inequality in Section~\ref{subsec:gauss-lower}, $861$ rational pairs $(r, g)$ for the inward replacement identity~\eqref{eq:one-sided}, $5{,}148$ segment comparisons for the two shell directions, $3$ threshold values of $\max(0, d - d^2)$, and $204$ atomic splitting budgets~\eqref{eq:dirac-split}.
  \item \emph{Word factorizations.} For each reduced row $w$ in $10$ illustrative rank-two pairs and $574$ benchmark pairs, the script checks six word conjugations against their letter factorizations and inverses ($120$ and $6{,}888$ comparisons, respectively). It tests distinctness of $a^j w a^{-j}$ for $j=1,2,3$ using a generator $a$ with another generator occurring in $w$, and checks cancellation of a right slide by its inverse on each pair.
\end{enumerate}

\subsection{Formal verification scope and upstream boundaries}\label{subsec:formal-scope}

The following Lean~4.36.0 sources in Google DeepMind's \texttt{formal-papers-2026} repository (revision \texttt{f9d1bd914e884d4f49573abc7aa3f2ba82fec413}) provide context. We inspected the source without replaying the proofs.
\begin{itemize}
  \item In \texttt{Papers.\allowbreak arxiv\_\allowbreak 2609\_\allowbreak 31363}~\cite{GoogleDeepMind2026MPA}, the finite-step comparison \texttt{perSample\allowbreak Obj\_\allowbreak le\_\allowbreak mpaOutput\_\allowbreak any} is in \texttt{Mpa\allowbreak Termination.lean}. The exact-limit comparison \texttt{ae\_\allowbreak perSample\allowbreak Obj\_\allowbreak le\_\allowbreak exactMpa\allowbreak Output} is in \texttt{MpaGlobal\allowbreak Optimality.lean}. The private lemma \texttt{global\_\allowbreak optimality\_\allowbreak core} takes almost-everywhere domination as a hypothesis for its fixed-loss error estimates. That file also contains the prior correction in Remark~\ref{rem:moving-mass} (\texttt{covering\allowbreak Mass\_\allowbreak bulk\_\allowbreak le\_\allowbreak pow\_\allowbreak finrank}, \texttt{covering\allowbreak Mass\_\allowbreak bulk\_\allowbreak lt\_\allowbreak mul\_\allowbreak rpow\_\allowbreak half}, \texttt{covering\allowbreak Mass\_\allowbreak gaussianReal\_\allowbreak le\_\allowbreak exp} and \texttt{rem\_\allowbreak covering\_\allowbreak mass\_\allowbreak omega\_\allowbreak counterexample}).
  \item \texttt{Papers.arxiv\_\allowbreak 2610\_\allowbreak 07162} (\texttt{JointExpansion.lean} \cite{GoogleDeepMind2026Hedging}) contains \texttt{two\_\allowbreak budget\_\allowbreak joint\_\allowbreak first\_\allowbreak order\_\allowbreak expansion}, the fixed-parameter smooth dual-budget expansion of \cite[Theorem~3.6]{Schneider2026}, cited only by way of contrast with the discrete Dirac splitting formula~\eqref{eq:dirac-split}.
\end{itemize}
Neither development proves the simultaneous limit, the fixed-scale criterion, the unit-graph results or the Gaussian expectation estimates for~\eqref{eq:def-Dn}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}